\documentclass[12pt,oneside,openany]{book}
\usepackage[paperwidth=6.5in,paperheight=9.5in,inner=.79in,outer=.79in,top=.93in,bottom=.9in,headheight=16pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,array,tikz,fancyhdr}
\definecolor{sea}{HTML}{006C70}
\definecolor{rust}{HTML}{AD4825}
\definecolor{navy}{HTML}{15334B}
\usepackage[colorlinks,allcolors=sea,hypertexnames=false,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Ayu Tukimiya},pdftitle={Sharp Mixing Times for Reflected Brownian Motion on the Birkhoff Polytope}}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathcal E}
\newcommand{\V}{\operatorname{Var}}

\newcommand{\tv}{\mathrm{TV}}

\newcommand{\fig}[2]{\begin{center}\begin{minipage}{\linewidth}\centering #1\par\smallskip\begin{minipage}{.97\linewidth}\small\color{navy}\refstepcounter{figure}\textbf{Figure \thefigure.} #2\end{minipage}\end{minipage}\end{center}}
\newcommand{\tab}[2]{\begin{center}\begin{minipage}{\linewidth}\centering \small\renewcommand{\arraystretch}{1.2}#1\par\smallskip\begin{minipage}{.97\linewidth}\refstepcounter{table}\textbf{Table \thetable.} #2\end{minipage}\end{minipage}\end{center}}
\makeatletter
\let\originalchapterhead\@makechapterhead
\newcommand{\division}[2]{%
  \clearpage\refstepcounter{part}\phantomsection
  \addcontentsline{toc}{part}{Part #1. #2}%
  \def\@makechapterhead##1{%
    {\noindent\color{sea}\large\bfseries Part #1\quad #2\par\smallskip
    \hrule\vspace{16pt}}
    {\noindent\large\bfseries Chapter \thechapter\par\medskip
    \noindent\huge\bfseries ##1\par\bigskip}
    \global\let\@makechapterhead\originalchapterhead}}
\renewcommand*\l@part[2]{\par\vskip3pt{\noindent\color{sea}\bfseries #1\par}\nobreak}
\makeatother
\newcommand{\B}{\mathcal B_k}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\op}{o_{\mathbb P}}
\newcommand{\Op}{O_{\mathbb P}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\vol}{\operatorname{vol}}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\cL}{\mathcal L}
\newcommand{\J}{\mathbf J}

\newcommand{\XX}{\mathcal X}
\newcommand{\flathead}[1]{\par\medskip\noindent\textbf{\color{sea}#1}\quad}
\newcommand{\citeproof}[1]{\par\smallskip\noindent{\small\color{sea}Proof in Chapter~\ref{#1}.}\par}

\newcommand{\leanrepo}{https://github.com/satoof2/sharp-mixing-birkhoff}
\newcommand{\leanrevision}{b90343d272bce37c269add5121ed875161d8bf28}
\newcommand{\leanproofs}{\leanrepo/tree/\leanrevision/lean}
\newcommand{\leanfile}[2]{\href{\leanrepo/blob/\leanrevision/lean/#1}{#2}}
\newcommand{\leanthm}[2]{\leanfile{BirkhoffMix/Audit.lean\#L#1}{\texttt{#2}}}
\begin{document}
\raggedbottom
\thispagestyle{plain}
\begin{center}
{\large\bfseries Sharp Mixing Times for Reflected Brownian\\Motion on the Birkhoff Polytope\par}
\smallskip Ayu Tukimiya\par
\end{center}
\noindent\textbf{Abstract.}
We determine the sharp mixing time and cutoff location for normally reflected Brownian motion with generator $\Delta$ on the Birkhoff polytope of order $k$ with the Frobenius metric. For every fixed total variation threshold $\alpha\in(0,1)$, both the worst-case and vertex mixing times are asymptotic to $1/(2k)$. As an application, we show that for the half-lazy unit rectangle walk on $k\times k$ integer contingency tables with all margins $n$, the mixing time divided by $kn^2$ tends to $1/2$ as first $n$ and then $k$ tend to infinity.

\par\medskip
\noindent{\large\bfseries Contents}\par\smallskip
\begingroup
\makeatletter
\footnotesize\linespread{.92}\selectfont
\renewcommand*\l@chapter{\@dottedtocline{0}{0pt}{1.9em}}
\@starttoc{toc}
\makeatother
\endgroup
\division{I}{Results and applications}
\chapter{The mixing problem}
\section{A table that remembers its diagonal}

Start with a permutation matrix. Give its entries Brownian noise subject to the row and column equations, and reflect normally whenever an entry reaches zero. How long does the table remember the permutation?

There are two competing features. At time zero only $k$ of the $k^2$ cells contain any mass. At equilibrium each cell has mean $1/k$, and a typical table has no entry larger than a constant times $(\log k)/k$. At the initial matrix $k^2-k$ coordinate inequalities are active. Even the description of a small move from this point involves many constraints.

The object throughout is the Birkhoff polytope
\[
 \B=\{x\in\R^{k\times k}:x\one=x^\top\one=\one,\ x\ge0\},
 \qquad k\ge2.
\]
The measure $\mu$ is relative volume divided by total relative volume. We write $I$ for the identity matrix, $\J$ for the matrix of ones and $U=\J/k$ for the barycenter.

\fig{\begin{tikzpicture}[scale=.47]
\foreach \b in {0,1,2}{
\begin{scope}[xshift=\b*8cm]
\foreach \i in {0,...,5}{\foreach \j in {0,...,5}{
\pgfmathtruncatemacro{\r}{mod(\i-\j+6,6)}
\pgfmathtruncatemacro{\a}{\b==0?(\r==0?100:0):(\b==1?(\r==0?60:8):(\r==0?28:(\r==1?23:(\r==2?17:(\r==3?14:(\r==4?11:7))))) )}
\fill[sea!\a] (\i,-\j) rectangle ++(1,-1);}
}
\draw[step=1,white] (0,-6) grid (6,0);\draw[navy] (0,-6) rectangle (6,0);
\end{scope}}
\node at (3,-7){\small $I$};\node at (11,-7){\small $0.52I+0.48U$};
\node at (19,-7){\small Circulant};
\end{tikzpicture}}{Three points of $\mathcal B_6$. Darkness is proportional to cell mass. The middle and right panels are deterministic examples of ways to redistribute mass.}

\section{The scale of the answer}

Let $X$ have generator $\Delta$ in the affine hull, with normal reflection. A free coordinate in an orthonormal frame has variance $2t$ at time $t$. The space of admissible increments has dimension
\[
 d=(k-1)^2.
\]
For perspective, squared displacement in free space has mean $2dt$. An equilibrium table is at squared distance about $k$ from $I$. Equating these two quantities gives the time $k/(2d)$, asymptotic to $1/(2k)$.

The calculation suggests a lower bound. Reflection can suppress outward motion, and a radial estimate makes the lower bound precise. The question for the upper bound is why the many constraints should permit mixing on exactly the same time scale. A trajectory can travel far and still have substantial information about its starting point.

Our answer uses the constraints twice. A large entry consumes much of the mass available in its row and column. The other entries then force repeated reflection, which reduces the large entry. A separate estimate controls how much reflection is common to all the rows. Together these estimates give a deterministic upper envelope for two random statistics.

\section{Distance to equilibrium}

Let $P_t$ be the transition semigroup of $X$. For probability measures $\nu,\gamma$ we use
\[
 \|\nu-\gamma\|_{\tv}=\sup_A|\nu(A)-\gamma(A)|.
\]
For densities with respect to the same measure this equals half the integral of the absolute difference. Define
\[
 F_k(x,t)=\|P_t(x,\cdot)-\mu\|_{\tv},\qquad
 D_k(t)=\sup_{x\in\B} F_k(x,t).
\]
At time zero both distances equal one. The mixing times are
\begin{align*}
 \tau_k(x,\alpha)&=\inf\{t:F_k(x,t)\le\alpha\},\\
 \tau_k^*(\alpha)&=\inf\{t:D_k(t)\le\alpha\}.
\end{align*}
The notation $\tau_k^I$ refers to $x=I$. Symmetry gives this same mixing time at any permutation matrix. All these quantities concern a specified initial point or a supremum over points. There is no averaging over the starting table.

\flathead{Thresholds.}
The value $1/4$ is a convenient example. The distinction between $1/4$ and, say, $10^{-3}$ matters at fixed dimension. Our asymptotic results apply to each of them with the same leading constant. The threshold is held fixed throughout the limit.

\section{Two applications of the continuous answer}

A table of counts has an additional scale. If all margins equal $n$, each cell lies between zero and $n$. Dividing by $n$ places the count table in $\B$. A unit move then has size of order $1/n$. At fixed $k$ this suggests observing $n^2$ steps.

There is a second conversion. Each move uses only two rows and two columns. Its variance in a specified tangent direction decreases as $k$ grows. This converts the decreasing continuous time $1/(2k)$ into a growing number of discrete steps of order $kn^2$.

\fig{\begin{tikzpicture}[>=stealth]
\node[draw=sea,fill=sea!6,minimum width=3.5cm,minimum height=1cm](a) at (0,0){Integer tables};
\node[draw=sea,fill=sea!6,minimum width=3.5cm,minimum height=1cm](b) at (6,0){Heat flow on $\B$};
\node[draw=rust,fill=rust!5,minimum width=3.5cm,minimum height=1cm](c) at (6,-2){Time $1/(2k)$};
\node[draw=rust,fill=rust!5,minimum width=3.5cm,minimum height=1cm](d) at (0,-2){Steps $\sim kn^2/2$};
\draw[->] (a)--node[above]{\small $n\to\infty$}(b);
\draw[->] (b)--node[right]{\small $k\to\infty$}(c);
\draw[->] (c)--node[above]{\small convert}(d);
\end{tikzpicture}}{Order of operations in the discrete application. The last panel represents an iterated limit.}

A second application concerns the width of the transition from a large distance to a small distance. A general inequality of Salez bounds the width in terms of the relaxation time and the mixing time. The sharp location obtained here supplies a numerical time scale for that inequality.

\chapter{Geometry and normalization}
\section{The affine hull}

The Frobenius inner product is
\[
 \langle x,y\rangle=\sum_{i,j}x_{ij}y_{ij}.
\]
We use $|x|$ for its norm. The tangent space is
\[
 V=\{v:v\one=v^\top\one=0\}.
\]
The upper left $(k-1)\times(k-1)$ block is a complete set of linear coordinates on $V$. The remaining row and column are determined by the equations. These coordinates are convenient for counting integral points. The Euclidean metric on that block alone would give a different diffusion.

With $P=I-\J/k$, the orthogonal projection onto $V$ is $\Pi v=PvP$. Its entrywise action is
\[
 (\Pi v)_{ij}=v_{ij}-v_{i\cdot}-v_{\cdot j}+v_{\cdot\cdot},
\]
where dots denote averages. The correction to one entry depends on noise in every cell. The same projection will appear in the boundary force.

\section{Faces and vertices}

A coordinate face is specified by $x_{ij}=0$. The inward normal in the affine hull is proportional to $\Pi e_{ij}$, where $e_{ij}$ is the matrix unit. In particular an inward push at $(i,j)$ subtracts mass elsewhere in its row and column. A unit coefficient of $\Pi e_{ij}$ adds $1/k^2$ at each cell in the complementary submatrix. For $k=2$ all four changes have equal absolute value.

\fig{\begin{tikzpicture}[scale=.82]
\foreach \i in {0,...,3}{\foreach \j in {0,...,3}{
\pgfmathtruncatemacro{\b}{(4*(\i==1)-1)*(4*(\j==1)-1)}
\ifnum\b<0 \fill[rust!22] (\i,-\j) rectangle ++(1,-1);
\else \fill[sea!18] (\i,-\j) rectangle ++(1,-1);\fi
\node at (\i+.5,-\j-.5){$\b$};}}
\draw[white,thick] (0,-4) grid (4,0);
\node[align=left,anchor=west] at (4.6,-2){\small $16\,\Pi e_{22}$\\[5pt]\small $k=4$\\[5pt]\small Row and column sums $0$};
\end{tikzpicture}}{A projected push at a single face. The coefficients shared by a row and a column are responsible for the negative drift of a large positive cell.}

By the Birkhoff theorem the vertices are exactly the permutation matrices. Every row is a probability vector, so $|x|^2$ ranges from $1$ to $k$. At a vertex, the decay of a single entry is informative about a whole class of entries. For a general initial point, large entries can coexist with rows that are nearly uniform.

\section{A family with two types of rows}

Choose an integer $r$ with $1\le r<k$ and form
\[
 x_r=\begin{pmatrix}
 I_r&0\\0&\J_{k-r}/(k-r)
 \end{pmatrix}.
\]
Here $\J_j$ denotes a square matrix of ones of order $j$. This example has largest entry one and squared norm $r+1$. The fraction of completely concentrated rows may converge to any number in $[0,1]$.

\tab{\begin{tabular}{lcc}
\toprule
Initial point&Largest entry&Squared norm\\\midrule
Barycenter&$1/k$&1\\
One concentrated row, $k\ge3$&1&2\\
Half concentrated, even $k\ge4$&1&$k/2+1$\\
Permutation matrix&1&$k$\\\bottomrule
\end{tabular}}{The two scalar observables carry different information about the initial table.}

The case $r=1$ explains a difficulty with moment bounds. A bounded squared norm is compatible with an entry of size one. Equilibrium assigns small probability to this event. A proof of the precise mixing location must control the residual mass in exceptional rows even after the squared norm has decreased substantially.

\section{Three clocks}

We also use the dilated table
\[
 Y(v)=kX(v/k^2).
\]
Its margins are $k$, its typical equilibrium entry has size one, and its generator is again $\Delta$. Write $\widehat\mu$ for its invariant law and $\widehat P_v$ for its semigroup. A dimensionless time $s$ is defined by $v=ks$.

\tab{\begin{tabular}{lll}
\toprule
Process&Time at parameter $s$&Margins\\\midrule
$X$&$s/k$&1\\
$Y$&$ks$&$k$\\
Unit walk, diffusion scale&$n^2ds/k$&$n$\\\bottomrule
\end{tabular}}{The last line is a fixed-$k$ asymptotic correspondence. The number of steps is rounded down.}

For example, at $s=1/2$ the same observation is $X(1/(2k))=Y(k/2)/k$. The corresponding walk time, before rounding, is
\[
 \frac{n^2d}{2k}=\frac{kn^2}{2}\left(1-\frac1k\right)^2.
\]
Here $d$ converts the diffusion speed and $n^2$ accounts for the mesh. The factor in parentheses matters when comparing clocks at fixed $k$.

The use of $Y$ allows a fixed time interval to sample Brownian fluctuations of order one. The total time available before mixing is of order $k$ in these units. This separation permits estimates on many short intervals followed by comparison at the longer scale.

\flathead{Generator convention.}
Some authors give Brownian motion generator $\Delta/2$. Every continuous mixing time quoted here doubles under that convention. Scaling all margins from one to $a$ multiplies times by $a^2$ for a fixed generator. In particular, a nonnegative matrix with equal margins and total mass one belongs to $k^{-1}\B$.

\chapter{Mixing times and cutoff}
\section{The main theorem}

\begin{theorem}[Location of mixing]\label{th:main}
For each fixed $0<\alpha<1$,
\[
 \lim_{k\to\infty} k\tau_k^I(\alpha)
 =\lim_{k\to\infty} k\tau_k^*(\alpha)=\frac12 .
\]
More precisely, for fixed $c>0$ with $c\ne1/2$,
\[
 \lim_{k\to\infty} F_k(I,c/k)
 =\lim_{k\to\infty} D_k(c/k)
 =\begin{cases}1&c<1/2,\\0&c>1/2.\end{cases}
\]
\end{theorem}
\citeproof{ch:finish}

The assertion for the supremum allows the initial table to depend on the dimension and the observation time. The vertex conclusion specifies an explicit sequence attaining the leading time. The theorem leaves open which point maximizes the distance in any given dimension.

\fig{\begin{tikzpicture}[xscale=8,yscale=2.8]
\draw[->] (0,0)--(1.12,0) node[right]{$c$};
\draw[->] (0,0)--(0,1.22) node[above]{TV};
\draw[sea,very thick] (0,1)--(.5,1);\draw[sea,very thick](.5,0)--(1,0);
\draw[rust,dashed] (.5,0)--(.5,1);
\foreach \y in {0,1}{\draw[sea,fill=white,thick] (.5,\y) circle[x radius=.009,y radius=.026];}
\node[left] at (0,1){1};\node[below] at (.5,0){$1/2$};
\node[below] at (1,0){1};
\end{tikzpicture}}{Limiting distance at heat time $c/k$. The open circles leave the value at $c=1/2$ unspecified.}

\section{The meaning of cutoff}

For a decreasing distance curve, cutoff means that the times to reach any two fixed levels in $(0,1)$ become asymptotically equal. In the present case there are two such curves, one for a specified start and one for the worst start. In both cases the location is explicit.

\begin{corollary}\label{co:ratio}
For $0<a<b<1$ the ratio of the times to reach $a$ and $b$ tends to one, both from $I$ and in the worst case. At any fixed level the ratio of the worst time to the time from $I$ also tends to one.
\end{corollary}
\citeproof{ch:finish}

The latter ratio is useful in simulation. A large collection of initial points is unnecessary to see the leading obstruction. A single permutation supplies a sharp lower bound. Upper bounds still require information uniform in the initial point.

\section{Width of the transition}

For $0<a<1/2$ define
\[
 w_k^*(a)=\tau_k^*(a)-\tau_k^*(1-a).
\]
Use the same convention for $w_k^I(a)$. A general window inequality due to Salez \cite{salez} yields the following estimate.

\begin{corollary}\label{co:window}
For every fixed $0<a<1/2$,
\[
 \max\{w_k^*(a),w_k^I(a)\}
 =O_a\left(\frac{\sqrt{\log k}}{k^{3/2}}\right).
\]
\end{corollary}
\citeproof{ch:finish}

The stronger spectral input discussed at the end of Chapter~\ref{ch:finish} improves this upper bound to $O_a(k^{-3/2})$. Either estimate controls a difference of quantiles. The distance between a given quantile and $1/(2k)$ may also involve a common shift. The window bound alone does not give a rate in Theorem~\ref{th:main}.

\section{The two sides of the threshold}

Below the threshold we use only a radial statistic. At $c/k$ the reflected path from $I$ is still highly likely to be in a ball about $I$ whose equilibrium mass vanishes. The argument applies to a range of convex bodies with a distant starting point.

Above the threshold we need more geometry. The following intermediate statement records the disappearance of very large entries exactly at the boundary between the two regimes.

\begin{proposition}\label{prop:vanish}
For each $\eta>0$,
\[
 \sup_{x\in\B}\PP_x\left\{
 \max_{ij}X_{ij}(1/(2k))>\eta\right\}\longrightarrow0.
\]
\end{proposition}
\citeproof{ch:compare}

This assertion concerns an unscaled coordinate on $\B$. The equilibrium maximum is much smaller than a fixed $\eta$. An additional argument is required to bring the maximum down to the equilibrium order and to control the joint law of all entries.

\chapter{Earlier bounds and the role of geometry}
\section{What a diameter bound sees}

Normal reflection in a bounded convex set is a classical example of a Markov process with a geometric constraint. Tanaka \cite{tanaka} constructs the reflected equation in a convex region. Bass and Hsu \cite{bass} relate reflection and the semimartingale structure of Brownian motion in Lipschitz domains. These results allow a pathwise analysis of a process whose analytic description is the Neumann heat equation.

Loper \cite{loper} bounds the distance to stationarity on a convex set in terms of a one-dimensional exit probability at the diameter scale. For $\B$ the squared diameter is $2k$. The two extreme matrices can have disjoint supports. A bound on this scale grows with $k$, whereas the time in Theorem~\ref{th:main} decreases.

The diameter treats even the longest directions as if they were equally accessible throughout the body. A neighborhood of a permutation matrix has little equilibrium mass. Quantifying how long it takes to leave that neighborhood is central to the problem.

\section{Spectral and entropic information}

For a uniform point on $\B$, row and column symmetries force the covariance on $V$ to be a scalar. It is bounded above by $1/d$ times the identity. Klartag's logarithmic isoperimetric bound \cite[Theorem 1.2]{klartag} then controls the Poincar\'e constant. We use the convention
\[
 \V_\mu f\le C_P\int|\nabla f|^2\dd\mu.
\]
On $\B$ this gives $C_P=O(\log k/k^2)$. Thus the relaxation time is much shorter than the worst mixing time. A point initial condition at a corner can cost far more than relaxing a small perturbation of equilibrium.

Li's dimension-free Harnack inequality \cite{li} supplies a way to start from a point. Combining this inequality with spectral decay yields a bound involving the diameter and $C_P$. Its size on $\B$ is summarized below. The estimates are presented as consequences of the indicated tools.

\tab{\begin{tabular}{ll}
\toprule
Input&Upper scale for $\tau_k^*(1/4)$\\\midrule
Diameter squared&$O(k)$\\
Harnack and logarithmic gap bound&$O(\sqrt{\log k/k})$\\
Reflection estimates and smoothing&$(1+o(1))/(2k)$\\\bottomrule
\end{tabular}}{The first two bounds use geometric quantities available for many convex bodies. The final estimate uses both families of margin equations.}

\section{Existence and location}

Salez \cite[Theorem 1 and Corollary 1]{salez} bounds the mixing window for non-negatively curved diffusions and gives a sufficient condition for cutoff. For a vertex start, the lower bound of order $1/k$ and the relaxation bound $O(\log k/k^2)$ above give a ratio of mixing time to relaxation time of at least order $k/\log k$. Thus the criterion already predicts a sharp transition from a vertex.

Where does that transition occur? Theorem~\ref{th:main} places it at $(1+o(1))/(2k)$ and shows that the same leading time suffices uniformly over all starting matrices. The constant comes from tracking how boundary reflection affects both the largest entry and the sum of squares of all entries.

\section{A comparison with independent exponentials}

Chatterjee, Diaconis and Sly \cite[Theorem 1]{cds} show that for a uniform matrix $X$ on $\B$, the law of $kX_{11}$ converges to the mean-one exponential law. This identifies the scale of a typical entry at equilibrium. To bound the mixing time we need control of the joint law of the entire matrix at a specified time.

Their construction \cite[Lemma 2.1]{cds} conditions an exponential array on an event of positive probability and rescales its upper left block. In Chapter~\ref{ch:transport} we compute a projection density by integrating over an orthogonal slice. This avoids conditioning on the null event of exact margins.

Here the product law is a tool for comparing two distributions on the same constrained set. Both have already evolved, or are at equilibrium. We show that a small relative entropy per coordinate and a bound on the largest coordinate give a small mean squared transportation cost per coordinate. A second application of the heat flow turns this cost into a useful entropy bound.

No claim of total variation approximation by a product law on the full matrix is possible. The uniform measure on the polytope is supported on a lower dimensional set. The proof keeps transportation in the ambient metric separate from the final total variation comparison within the polytope.

\section{Where the sharp estimate enters}

The arguments based on curvature and isoperimetry enter after the largest entries are controlled. Sharpness comes from a one-dimensional Brownian maximum with a linear penalty, averaged over the entries of a row. The choice of the maximizing time depends on the same noise that drives reflection. The dependence matters most for the start with one exceptional row in Chapter~2.

The method of proof consequently distinguishes two averages. For an average over the entire table a uniform concentration argument suffices. For an individual row we construct a second reflected path in which only its noise on a short interval has been replaced. This permits a conditional estimate without a uniformity cost exponential in the number of columns.

\chapter{How the largest entries disappear}
\section{Forces at a face}

This chapter describes the estimates responsible for the location of mixing. They are stated for the process $Y$ with margins $k$. Let $A$ have independent Brownian entries of variance rate two, and let $B=\Pi A$. The equations of reflection have the form
\begin{align*}
 Y_{ij}(v)={}&Y_{ij}(0)+B_{ij}(v)+L_{ij}(v)\\
 &-R_i(v)-C_j(v)+G(v).
\end{align*}
Here $L_{ij}$ is nondecreasing and increases only at zeros of $Y_{ij}$. The last three terms use the row, column and overall averages of $L$. The normalization of the local pushes is specified in Chapter~\ref{ch:brown}.

Suppose a cell stays large during a time interval. Its own cumulative push has zero increment. Pushes in its row and column pull it down. The overall average offsets part of that pull. A bound on the latter term by itself would say little about the two negative terms.

\section{Two reflection estimates}

For a function of the microscopic time $v$, let $\Delta_I$ denote its increment between $ku$ and $kt$ when $I=[u,t]$. The following propositions hold with probability tending to one uniformly over the initial table. In each statement the minimum interval length $\lambda>0$ and the tolerance $\eta>0$ are fixed. All indicated intervals lie in $[0,3]$.

\begin{proposition}[Reflection in one row and column]\label{prop:A}
Fix $0\le x<1$. Simultaneously for all cells and all intervals of length at least $\lambda$, if
\[
 Y_{ij}(ks)\ge kx\qquad(s\in I),
\]
then
\[
 \frac{\min(\Delta_I R_i,\Delta_I C_j)}{k|I|}
 \ge \frac1{1-x}-\eta .
\]
\end{proposition}
\citeproof{ch:row}

For example, an entry occupying half its row throughout the interval forces the mean push in that row to grow at rate at least $2-\eta$. The singularity as $x$ approaches one expresses the shortage of space available to the other entries. The assertion uses fixed $x$.

For the second estimate define
\[
 M(s)=\max_{ij}Y_{ij}(ks)/k,\qquad
 Q(s)=k^{-3}\sum_{ij}Y_{ij}(ks)^2 .
\]
The quantity $Q$ is the average of the normalized cell size seen by a unit of mass sampled from the table. Thus $0\le Q\le M\le1$.

\begin{proposition}[Reflection averaged over the table]\label{prop:B}
Fix $0\le b<m$. Simultaneously for all intervals of length at least $\lambda$, if $Q\ge b$ and $M\le m$ throughout $I$, then
\[
 \frac{\Delta_I G}{k|I|}\ge \frac1{1-b/m}-\eta .
\]
\end{proposition}
\citeproof{ch:global}

A large value of $Q/M$ indicates that a substantial fraction of the mass is held in cells near the largest size. The remaining mass must accommodate the smaller fluctuations of the table. The two propositions measure this shortage at different resolutions.

\fig{\begin{tikzpicture}[xscale=8,yscale=.68]
\draw[->] (0,0)--(1.08,0) node[right]{$x$};
\draw[->] (0,0)--(0,6.6);
\draw[thick,sea,domain=0:.835,samples=80] plot(\x,{1/(1-\x)});
\foreach \x/\y in {0/1,.5/2,.75/4}{
\draw[navy!50,dashed](0,\y)--(\x,\y)--(\x,0);
\fill[rust](\x,\y) circle[x radius=.009,y radius=.105];\node[left] at (0,\y){\small \y};}
\node[below] at (.5,0){$1/2$};\node[below] at (.75,0){$3/4$};
\node[anchor=west] at (.08,5){$1/(1-x)$};
\end{tikzpicture}}{The lower rate in Proposition~\ref{prop:A} before the tolerance is subtracted. The same curve at $x=b/m$ gives the global estimate.}

\section{The comparison curves}

An entry can become the largest entry at a random time. The argument uses an estimate holding on all intervals simultaneously so it can follow the entry selected at the end of an interval. The natural quantity to follow is
\[
 H=M+Q/2.
\]
An energy identity removes the common reflection term from the increments of a positive cell plus $Q/2$. This suggests comparing $H$ and $Q$ together.

\begin{proposition}[Simultaneous comparison]\label{prop:curve}
For fixed $\delta>0$ put $z(s)=1+\delta-\sqrt{2s}$. With probability tending to one, uniformly in the initial point,
\[
 H(s)< z(s)+z(s)^2/2,\qquad Q(s)< z(s)^2
\]
for every $0\le s\le1/2$.
\end{proposition}
\citeproof{ch:compare}

\fig{\begin{tikzpicture}[xscale=16,yscale=3]
\draw[->] (0,0)--(.56,0) node[right]{$s$};
\draw[->] (0,0)--(0,1.65);
\draw[sea,very thick,domain=0:1,samples=90,variable=\t]plot({\t*\t/2},{1-\t+(1-\t)^2/2});
\draw[rust,very thick,domain=0:1,samples=90,variable=\t]plot({\t*\t/2},{(1-\t)^2});
\foreach \y in {1,1.5}\node[left] at (0,\y){\small \y};
\node[below] at (.5,0){$1/2$};
\node[sea] at (.27,.91){$z+z^2/2$};
\node[rust] at (.055,.17){$z^2$};
\end{tikzpicture}}{Limiting upper envelopes as $\delta$ decreases to zero. Individual trajectories need not follow these curves. Each envelope constrains the possible slope at first contact with the other.}

\chapter{From cell sizes to total variation}
\section{A smaller spatial scale}

The disappearance of entries of order $k$ in $Y$ leaves open a wide range of possible cell sizes. For example, a row spread equally over $\sqrt k$ cells would still have entries of order $\sqrt k$. At equilibrium the largest entry in the entire table is at most of logarithmic order with high probability.

The next proposition bridges this gap. For a family of random variables indexed by the starting table, $Z_k=\Op(a_k)$ means that for each $\eta>0$ a constant $C$ can be chosen so that
\[
 \limsup_{k\to\infty}\sup_x\PP_x\{|Z_k|>Ca_k\}<\eta .
\]
The corresponding $\op$ notation denotes uniform convergence in probability after division by $a_k$.

\begin{proposition}\label{prop:small}
For each fixed $0<\epsilon<1$ there exists $C_\epsilon<\infty$ such that, with $Y(0)=kx$,
\[
 \sup_{x\in\B}\PP_{kx}\left\{
 \sup_{(1/2+\epsilon)k\le v\le 2k}
 \max_{ij}Y_{ij}(v)> C_\epsilon\log k
 \right\}\longrightarrow0 .
\]
\end{proposition}
\citeproof{ch:small}

An interval estimate which allows a small multiple of the total push as an error will be useful here. It permits short intervals with an exceptionally large amount of reflection. The total push is then absorbed into a multiple of the energy.

\section{Why a statement about the joint law is needed}

An entry bound alone gives no absolute continuity. A deterministic matrix with every entry equal to one meets the strongest possible maximum bound on $k\B$, but its law is singular. Brownian evolution for an additional time makes the law absolutely continuous. The first entropy estimate after this evolution will still be too large for a direct conclusion about mixing.

To describe the second step write $D(\nu\Vert\gamma)$ for relative entropy, with value $+\infty$ when absolute continuity fails. Let $W_2$ denote the quadratic Wasserstein distance computed with the Frobenius metric. The following comparison does not involve time.

\begin{proposition}\label{prop:transport}
Put $L=(\log k)^2$. Let $\nu_1,\nu_2$ be supported on the part of $k\B$ where each entry is at most $L$. If both satisfy
\[
 D(\nu_i\Vert\widehat\mu)\le Ck\log k,
\]
then
\[
 W_2^2(\nu_1,\nu_2)=O_C(k^{3/2}\log^{9/2} k).
\]
\end{proposition}
\citeproof{ch:transport}

The ambient matrix has $k^2$ coordinates, and the right hand side is $o(k^2)$. This improvement over a cost of order $k^2$ is what permits mixing in an arbitrarily small fixed fraction of the time scale $k$.

\section{Successive regularizations}

The transition from a coordinate estimate to total variation uses intervals of length $u=\epsilon k$ in the $Y$ clock. The following table records the sizes that suffice. The starting law and the law after the first interval may each be restricted to an event of probability tending to one.

\tab{\begin{tabular}{ll}
\toprule
Stage&Estimate\\\midrule
Initial restriction&Maximum $\le C\log k$\\
First interval&Entropy $O(k\log k)$\\
Second restriction&Maximum $\le(\log k)^2$\\
Transport comparison&Cost $O(k^{3/2}\log^{9/2}k)$\\
Second interval&Entropy $O(k^{1/2}\log^{9/2}k)$\\
Third interval&TV tending to zero\\\bottomrule
\end{tabular}}{Chapter~\ref{ch:small} controls both restrictions of the evolving law. Lemma~\ref{lem:tail} controls the restriction of the stationary law.}

The target of the transportation comparison is also restricted, because the uniform measure places some mass on large entries. Its conditional density relative to the unrestricted measure is bounded by $1+o(1)$. This allows the argument to return to the invariant measure at the second smoothing step.

\chapter{Integer contingency tables}
\section{The unit rectangle walk}

Let $\XX_{k,n}=n\B\cap\Z^{k\times k}$ and $\pi_{k,n}$ be uniform on this finite set. Independently at each step, hold with probability $1/2$. Otherwise choose an unordered pair of rows and an unordered pair of columns uniformly and choose a sign with equal probabilities. Add the resulting signed rectangle
\[
 (e_i-e_j)(e_l-e_m)^\top,\quad i<j,\quad l<m.
\]
A proposal producing a negative entry is rejected and counts as a step. In this chapter $e_i$ denotes a coordinate vector. The transition matrix is denoted by $K_n$, suppressing $k$.

\fig{\begin{tikzpicture}[>=stealth]
\node at (1,0){$\begin{pmatrix}3&0&1\\0&2&2\\1&2&1\end{pmatrix}$};
\node at (5,0){$\begin{pmatrix}-1&1&0\\1&-1&0\\0&0&0\end{pmatrix}$};
\node at (9,0){$\begin{pmatrix}2&1&1\\1&1&2\\1&2&1\end{pmatrix}$};
\node at (3,0){$+$};\node at (7,0){$=$};
\end{tikzpicture}}{An accepted proposal at $k=3$, $n=4$. Reversing the sign at the initial point would decrease two zero entries and produces a holding step.}

The walk is reversible because each permitted directed increment has the same probability as its reverse. The rejection rule is important. Resampling until a move succeeds can give a different invariant law.

\section{Earlier work on tables}

The fixed-size table problem is classical. Diaconis and Sturmfels \cite[Section 2.3, pp.~373--374]{ds} report a result of Diaconis and Saloff-Coste for a rectangle walk on the scale of the squared graph diameter. For the complete equal-margin tables here this diameter is between $n\sqrt{2k}/2$ and $kn$, as shown in Chapter~\ref{ch:paths}. In the equal-margin setting the total count $N=kn$ and the margin $n$ differ by a fixed factor when $k$ is fixed. An order estimate in $N$ with constants depending on the shape does not determine their dependence on $k$.

The distribution on tables matters as well. Conditioning independent Poisson counts on margins can give weights proportional to $\prod_{ij}(x_{ij}!)^{-1}$. Our measure counts each table once. The issue already arises at $k=n=2$, where the three possible tables have equal mass here and relative factorial weights $1:4:1$.

A rectangle heat bath redraws the chosen subtable from the entire feasible segment. Its jump can be comparable to $n$. The present walk performs a unit change even when the available segment is long. The limiting differential operator below records this choice.

OpenAI \cite[Theorem 1.1]{openai} gives an exact uniform sampler for arbitrary prescribed margins. Its expected bit complexity is polynomial in both dimensions and the binary length of the margins. For $\XX_{k,n}$ this gives a polynomial in $k$ and $\log(n+1)$. Here the transition rule is fixed in advance. We count the attempted unit moves needed to reach a given total variation threshold and determine the leading constant in the iterated limit.

\section{A uniform profile limit}

For $a\in\XX_{k,n}$ set
\[
 D_n(a,m)=\|K_n^m(a,\cdot)-\pi_{k,n}\|_{\tv}.
\]
The continuous and discrete stationary measures are mutually singular. The two quantities in the next comparison are real-valued distance profiles, each computed with its own stationary measure.

\begin{theorem}\label{th:profile}
For each fixed $k\ge2$,
\[
 \lim_{n\to\infty}\sup_{\substack{a\in\XX_{k,n}\\t\ge0}}
 \left|D_n(a,\lfloor n^2t\rfloor)-F_k(a/n,t/d)\right|=0 .
\]
Let $T_n(a,\alpha)$ be the first step with distance at most $\alpha$. For each fixed $0<\alpha<1$,
\[
 \max_a\left|T_n(a,\alpha)/n^2-d\tau_k(a/n,\alpha)\right|
 \longrightarrow0.
\]
\end{theorem}
\citeproof{ch:profile}

In particular, the same clock applies at $nI$ and at an interior point. At the vertex only a small fraction of proposals are legal. An argument based solely on the interior covariance would leave the behavior at these initial points undetermined.

\section{The iterated limit}

Write $T_{k,n}^*(\alpha)=\max_a T_n(a,\alpha)$ and $T_{k,n}^I(\alpha)=T_n(nI,\alpha)$.

\begin{theorem}\label{th:discrete}
For $\sigma\in\{I,*\}$ and every fixed $0<\alpha<1$,
\[
 \lim_{k\to\infty}\lim_{n\to\infty}
 \frac{T_{k,n}^{\sigma}(\alpha)}{kn^2}=\frac12 .
\]
For fixed $c>0$ the corresponding TV distances at $\lfloor ckn^2\rfloor$ steps have iterated limit one if $c<1/2$ and zero if $c>1/2$.
\end{theorem}
\citeproof{ch:profile}

In terms of the total count $N=kn$, the natural denominator is $N^2/k$. The result gives a leading constant for this normalization. Even a relative error uniform over all $k$ sufficiently large would require information on how large $n$ must be as a function of $k$.

\section{When both parameters grow}

An initially concentrated table loses diagonal mass only through legal proposals. In low density this restriction is severe. A first-moment calculation suffices to separate the two limits.

\begin{proposition}\label{prop:obstruction}
Let $n=k$ and start at $kI$. For $0<\delta<1$, at
\[
 m=\lfloor(1-\delta)k^3\log k\rfloor
\]
the distance to $\pi_{k,k}$ tends to one. In particular, the ratio in Theorem~\ref{th:discrete} diverges along this diagonal for both choices of $\sigma$.
\end{proposition}
\citeproof{ch:profile}

The obstruction persists even if attention is restricted to the single statistic $\tr X$. It concerns the number of attempted steps. A clock that counts only changes of state would require a separate analysis.

\chapter{Examples and questions}
\section{A one-dimensional check}

At $k=2$ a point of $\B$ has the form
\[
 x(u)=\begin{pmatrix}u&1-u\\1-u&u\end{pmatrix},
 \qquad 0\le u\le1.
\]
The induced segment has length two. In parameter $u$ the generator is $\frac14\partial_u^2$ with reflecting endpoints. The corresponding integer chain has $n+1$ points and moves one step each way with probability $1/4$ when both neighbors are present.

\begin{proposition}\label{prop:segment}
The continuous density relative to uniform measure on the parameter interval is
\[
 1+2\sum_{j\ge1} e^{-j^2\pi^2t/4}
 \cos(j\pi u)\cos(j\pi w).
\]
For this continuous kernel each endpoint maximizes TV at every positive time. The eigenvalues of the finite chain are
\[
 \cos^2\!\left(\frac{j\pi}{2(n+1)}\right),
 \qquad j=0,\ldots,n.
\]
\end{proposition}
\citeproof{ch:profile}

This example checks both the normalization of the heat operator and the holding probability in the discrete approximation. With only one independent rectangle, the distinction between the intrinsic length and a free cell coordinate is already visible.

\section{What the threshold does not specify}

For large $k$ all the fixed quantiles of the worst distance have the same leading term. A more detailed question asks for a centering $b_k$ and a smaller scale $w_k$ such that
\[
 D_k(b_k+c w_k)
\]
has a nonconstant limiting profile. Even the order of the smallest such scale is open in this analysis. At a finer resolution, the time at which the largest entry disappears and the time at which the full distribution mixes need not coincide.

\flathead{Extremal points.}
Is $D_k(t)=F_k(I,t)$ for every $k$ and every $t>0$? Symmetry compares vertices with one another. A comparison between a vertex and a point on a lower-dimensional face with fewer constraints would require additional information on the heat kernel as a function of the starting point.

\flathead{Unequal margins.}
A rectangular transportation polytope still has row and column constraints. The equilibrium means, the projected directions and the amount of mass available to a row all change. It would be useful to identify a deterministic comparison for the largest entries when the row masses themselves have a nontrivial limiting distribution.

\flathead{Uniform approximation.}
One may ask for a sufficient growth condition on $n=n(k)$ under which the iterated answer holds along a sequence. Proposition~\ref{prop:obstruction} gives a reason to track attempted moves near a vertex. The proof of Theorem~\ref{th:profile} permits its regularity constants to depend on $k$.

\section{Organization of the proofs}

\tab{\begin{tabular}{lp{6.8cm}}
\toprule
Question&Main ingredients\\\midrule
Early separation&Radial displacement and stationary trace\\
Large cells&Short Brownian increments and an independent replacement of one row\\
Sharp time&Comparison of the maximum and energy at first contact\\
Final mixing&Coupling and heat flow\\
Discrete limit&Paths, graph regularity and the weak heat equation\\\bottomrule
\end{tabular}}{The continuous mixing argument is independent of the discrete approximation.}

To follow the upper bound, start with the two possible ways a table could retain a large entry. A single exceptional cell calls for control of its own row and column. Many large cells also raise the sum of squares, bringing the table average into play. Chapter~\ref{ch:compare} uses both estimates up to the first possible failure of either comparison. This is where the constant $1/2$ enters the upper bound. Chapters~\ref{ch:small}--\ref{ch:finish} have a different task. They must bring the whole law close to equilibrium within an arbitrarily small additional fraction of the mixing time.

The lower bound and the stationary estimates can be read separately. For the upper bound, the central argument is the one-row estimate. Readers interested in lattice approximation may proceed directly to Chapter~\ref{ch:paths} after the definition of the Neumann semigroup.

\chapter*{Formal verification in Lean 4}
\addcontentsline{toc}{chapter}{\protect\numberline{}Formal verification in Lean 4}
\markboth{Formal verification in Lean 4}{}

The Lean~4 proofs are available in the \texttt{lean/} directory of
\begin{center}
\href{\leanproofs}{\texttt{github.com/satoof2/sharp-mixing-birkhoff}}.
\end{center}
The \leanfile{THEOREMS.md}{theorem index} pairs each of the 39 numbered
results with its Lean declarations at revision \texttt{b90343d}.
The table lists the names of the main theorems in the namespace
\texttt{BirkhoffMix.Audit}.

\begin{center}
{\small\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}l@{}}
\toprule
Theorem~\ref{th:main} (continuous cutoff) &
  \leanthm{27}{continuous}, \leanthm{32}{continuous\_step}\\
Theorem~\ref{th:profile} (uniform limit) &
  \leanthm{98}{profile\_sup}, \leanthm{110}{crossing}\\
Theorem~\ref{th:discrete} (iterated limit) &
  \leanthm{119}{discrete}\\
\bottomrule
\end{tabular*}}
\end{center}

In Theorem~\ref{th:profile}, \texttt{profile\_sup} takes the supremum over
all initial tables and all $t\ge0$ together. The second assertion,
\texttt{crossing}, concerns the first step at which the distance is at most
a fixed threshold.
For Theorem~\ref{th:discrete}, Lean first proves that the limit as
$n\to\infty$ exists for each $k\ge2$, then takes the limit of the
resulting function as $k\to\infty$.

The \leanfile{BirkhoffMix/Audit.lean\#L45}{formal proof} of
Lemma~\ref{lem:gap} derives the logarithmic estimate
from the stronger dimension-free Poincar\'e bound of Bizeul, Klartag
and Lehec~\cite{bkl}. The build includes a
\leanfile{KlsLean/README.md}{Lean proof of that bound}.

To check the main statements with Lean~4.36.0, run \texttt{lake build}
and then \leanfile{Checks.lean}{\texttt{lake env lean Checks.lean}} in \texttt{lean/}.
The \leanfile{AUDIT.md}{axiom audit} found only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.

\division{II}{Proofs}
\chapter{Reflected motion in matrix coordinates}\label{ch:brown}
\section{Construction and the boundary}

All Euclidean operations on an affine subspace below use its induced metric. We translate the affine hull to $V$ when applying results on Euclidean domains. We first give the common construction on $K=a\B$ with $a>0$. Write $\pi$ for normalized volume on $K$ in this chapter.

The closed symmetric form is
\[
 \E(f,g)=\int_K\langle\nabla f,\nabla g\rangle\dd\pi,
 \qquad f,g\in H^1(K).
\]
Sobolev spaces are taken on the relative interior. The form includes constants, and the semigroup is conservative. Its generator is the weak Neumann Laplacian. The use of $H^1$ allows tests with arbitrary boundary trace. This convention will also identify the limiting form of the rectangle walk.

\begin{lemma}\label{lem:reflection}
For each starting point of $K$ the Neumann process has a continuous version driven by a matrix $A$ of independent Brownian motions of variance rate two. With $B=\Pi A$ it has the representation
\[
 Z(v)=Z(0)+B(v)+\Pi L(v).
\]
Each component of $L$ is continuous, nondecreasing, initially zero, and its Stieltjes measure is supported on the zero set of the corresponding component of $Z$. The path $Z$ can be chosen as a nonanticipating function of the initial point and driving noise.
\end{lemma}

\begin{proof}
We describe a measurable construction of the convex Skorokhod map used in \cite{tanaka}. This will allow us to restart the process at random positions using new driving increments in Chapter~\ref{ch:copy}. Work on a fixed finite time interval. Let $w$ be a continuous input in the affine hull with $w(0)\in K$, including the initial position. We seek $Z=w+D$, with $D(0)=0$ of bounded variation and its variation directed inward.

On a uniform partition set $Z_0=w(0)$ and project $Z_{j-1}+\Delta w_j$ onto $K$ by nearest-point projection to obtain $Z_j$. Write $D_j=Z_j-w_j$. The correction $\Delta D_j$ satisfies
\[
 \langle y-Z_j,\Delta D_j\rangle\ge0\qquad(y\in K).
\]
If $o$ is the center of a relative ball of radius $r>0$ in $K$, choosing its point opposite to $\Delta D_j$ gives
\[
 r|\Delta D_j|\le\langle o-Z_j,\Delta D_j\rangle.
\]
On a grid interval $[s,t]$ let $\omega$ be the oscillation of $w$ and $V_{s,t}$ the sum of the lengths of its projection corrections. Substitute $Z_j=Z_s+(w_j-w_s)+(D_j-D_s)$ and sum. Telescoping the squares of $D_j-D_s$ gives
\[
 (r-\omega)V_{s,t}
 \le \operatorname{diam}(K)|D_t-D_s|-\tfrac12|D_t-D_s|^2
 \le \tfrac12\operatorname{diam}(K)^2 .
\]
A bounded number of grid intervals with $\omega\le r/2$ covers the time horizon for every sufficiently fine partition by uniform continuity. Hence the total variation is uniformly bounded. Repeating the calculation with test point $Z_s$ gives
\[
 |D_t-D_s|^2\le 2\omega V_{s,t}.
\]
Thus the linear interpolations are relatively compact in the uniform topology as the mesh tends to zero. Each limit stays in $K$ after addition of the input and the limiting correction has bounded variation.

For any $y\in K$ the discrete projection inequalities pass to
$\int_s^t\langle y-Z,\dd D\rangle\ge0$ on every interval by uniform convergence and the variation bound. A countable dense family of test points suffices to identify the inward normal direction almost everywhere for the variation measure. In particular the correction is constant in the interior. For two solutions with the same input, the difference is of bounded variation and the normal inequalities make its squared norm nonincreasing. This proves uniqueness and hence convergence of the whole sequence.

The approximations stopped at the preceding grid point have the same limit, since the maximal single-step change tends to zero. At each time they are Borel functions of the initial point and the input up to that time. The limiting continuous path is therefore jointly measurable and nonanticipating. Uniqueness makes these constructions consistent on successive time intervals. Take $w=Z(0)+\Pi A$, whose noise has covariance rate twice the identity on $V$.

For clarity, a normal at $z$ is taken inward when its scalar product with $w-z$ is nonnegative for all $w\in K$. At a boundary point the cone is generated by $\Pi e_{ij}$ for the active inequalities $z_{ij}=0$. This is the polar description of the intersection of the corresponding tangent half-spaces. There is a nonnegative representation on a linearly independent subfamily. Indeed, a linear dependence permits decreasing one coefficient to zero while retaining nonnegativity of all coefficients.

For the direction of $\dd D$ relative to its variation, take the almost everywhere limit of left increments of $D$ divided by the corresponding variation increments, by one-sided differentiation of measures. Use zero when the denominator vanishes or a direction is undefined. Order the finitely many independent subfamilies and use the first feasible representation. For fixed dimension the resulting coefficients are measurable and bounded for a unit normal, by taking the largest inverse norm among the finitely many linear systems. Integrating them against the variation gives $L$. The variation is atomless since the reflected path and the driving path are continuous. The construction requires no uniqueness for the individual coefficients.

To identify the law with the Neumann process, use the semimartingale representation of Bass and Hsu \cite[Theorem 1]{bass} on a bounded Lipschitz domain and change time by a factor of two. One can first start with normalized volume. The edge intersections of facets have surface measure zero, so in stationarity the boundary local time charges none of them, by its surface Revuz measure. On each open facet the normal in that representation is the normal of the convex set. Pathwise uniqueness identifies the two laws for almost every starting point by disintegration.

For two starting points driven by the same noise, the squared distance receives only finite-variation terms. Each is nonpositive by the inward normal inequality with the other path as test point. Thus
\[
 |Z^x(v)-Z^y(v)|\le |x-y|,\qquad v\ge0.
\]
The reflected semigroup carries continuous functions to continuous functions. It therefore gives the continuous version of the Neumann semigroup, unique by full support. The heat kernel discussed below agrees with this version. In particular a vertex is a legitimate initial condition.
\end{proof}

\section{The projected pushes}

Hereafter $a=k$ unless specified. In components we write
\begin{align*}
 R_i(v)&=k^{-1}\sum_j L_{ij}(v),&
 C_j(v)&=k^{-1}\sum_i L_{ij}(v),\\
 G(v)&=k^{-2}\sum_{ij}L_{ij}(v).
\end{align*}
Then $G$ is the mean of either family $R_i,C_j$. The formula for $\Pi$ gives
\begin{equation}\label{eq:sk}
 Y_{ij}=Y_{ij}(0)+B_{ij}+L_{ij}-R_i-C_j+G .
\end{equation}
The components of the noise have covariance
\[
 \EE B_{ij}(v)B_{rl}(v)
 =2v(\delta_{ir}-1/k)(\delta_{jl}-1/k).
\]
In particular the difference $A_{ij}-B_{ij}$ has variance rate at most $4/k$. For a fixed finite time window it is uniformly small in every entry with high probability. The same conclusion on an interval of length proportional to $k$ would not follow from this calculation.

\section{The energy identity}

Let $P(v)=\max_{ij}Y_{ij}(v)$, where $P$ with a scalar argument in this part denotes a maximum rather than a semigroup. Put
\[
 q(v)=|Y(v)|^2/k^2,\qquad \gamma=d/k^2.
\]
The deterministic inequalities
\[
 1\le q(v)\le P(v)\le k
\]
follow from the total mass and the row bounds. It is useful that $q$ is bounded by the maximum with coefficient one.

\begin{lemma}\label{lem:ito}
There is a continuous martingale $N$ such that
\[
 q(v)-q(u)=2\gamma(v-u)-2(G(v)-G(u))+N(v)-N(u)
\]
for every $0\le u\le v$. On $[0,3k]$,
\[
 \sup|N|=\Op(1),\qquad
 \PP\{G(3k)>5k\}=o(1)
\]
uniformly over the starting point.
\end{lemma}

\begin{proof}
The trace of the quadratic variation of the Brownian part per unit time is $2d$. Since $\Pi Y=Y-\J$ and a local push occurs at a zero,
\[
 \langle Y,\Pi\dd L\rangle
 =\langle Y-\J,\dd L\rangle=-k^2\dd G.
\]
It\^o's formula now gives the identity, with
\[
 N(v)=2k^{-2}\int_0^v\langle Y,\dd B\rangle .
\]
Its variation satisfies
\[
 \frac{\dd[N]_v}{\dd v}
 =8k^{-4}|\Pi Y(v)|^2\le 8/k.
\]
Doob's second moment inequality gives the first probability bound. The identity with $u=0$, $q(0)\le k$ and $q(3k)\ge0$ gives the other.
\end{proof}

For later use, for any fixed $b>0$ one can choose a fixed $C_b$ such that, with probability tending to one,
\begin{equation}\label{eq:draw}
 B_{ij}(v)-B_{ij}(u)\le b(v-u)+C_b\log k
\end{equation}
simultaneously for all cells and $0\le u\le v\le3k$. To see this, start at each integer time up to $3k$, and bound the supremum of the future increment less $b$ times its duration. The exponential martingale gives an upper tail at most $e^{-bz}$ at height $z$, since the variance rate is at most two. The oscillations in the unit intervals have Gaussian tails by the reflection principle. Rounding $u$ down to an integer and adding both bounds proves \eqref{eq:draw} by a union bound. We also have
\[
 \max_{ij}\sup_{v\le3k}|B_{ij}(v)|
 =\Op(\sqrt{k\log k}).
\]

\chapter{Equilibrium and early separation}\label{ch:lower}
\section{A radial estimate}

In this section we work on $\B$ itself. Let $\sigma$ be a starting point and let $Z_t=|X(t)-\sigma|^2$. For each inward push at a point $x$, the scalar product of that push with $x-\sigma$ is nonpositive. Consequently
\[
 Z_t\le 2dt+M_t,\qquad
 M_t=2\int_0^t\langle X(r)-\sigma,\dd B(r)\rangle .
\]
The diameter bound $|x-y|^2\le2k$ follows from nonnegativity and $|x|^2,|y|^2\le k$. It gives $\EE M_t^2\le16kt$. No stationarity assumption on the starting point is involved.

\begin{lemma}\label{lem:early}
For $0<c<1/2$, $F_k(I,c/k)\to1$. Moreover, at each fixed level $0<\alpha<1$,
\[
 \tau_k^I(\alpha)\ge\frac1{2k}-O_\alpha(k^{-2}).
\]
\end{lemma}

\begin{proof}
Let $A>0$ and $t=(1/2-A/k)/k\ge0$. Since $d\le k^2$, the mean term $2dt$ is at most $k-2A$. The probability that $Z_t>k-A$ is at most $8/A^2$ by the martingale bound.

At equilibrium, write $W$ for the random table. We have
\[
 |W-I|^2=k+|W|^2-2\tr W,\qquad
 \EE\tr W=1 .
\]
The equilibrium probability of the ball $Z\le k-A$ is thus at most $2/A$. The difference of the two ball probabilities is at least $1-8/A^2-2/A$. A sufficiently large fixed $A$ gives the threshold bound. Taking $A=(1/2-c)k$ gives convergence to one.
\end{proof}

\fig{\begin{tikzpicture}[xscale=1.15,yscale=.9]
\draw[navy,thick] (0,0)--(3.8,1.55)--(7,0)--(3.8,-1.55)--cycle;
\begin{scope}\clip (0,0)--(3.8,1.55)--(7,0)--(3.8,-1.55)--cycle;
\fill[sea!14](0,0) circle (2.8);
\draw[sea,thick](0,0) circle (2.8);\end{scope}
\fill[rust] (0,0) circle (.06) node[left]{$I$};
\fill[navy](3.8,0) circle (.06) node[right]{$U$};
\draw[->,rust,thick] (0,0)--(2.8,0);
\node[above] at (1.8,0){\small $\sqrt{k-A}$};
\end{tikzpicture}}{Schematic section through the starting vertex. The same ball tests concentration of the moving law and small mass under the uniform law.}

\section{A stationary cell}

We return to the dilation $k\B$. Let $W$ have law $\widehat\mu$ and write $Z=W_{11}$. Its mean is one by column symmetry. We record two consequences of convexity.

\begin{lemma}\label{lem:tail}
The survival function $S(t)=\PP(Z\ge t)$ satisfies
\[
 S(t+u)\le S(t)S(u)\quad(t,u\ge0).
\]
Consequently $\EE Z^2\le2$ and $S(2j)\le2^{-j}$ for integers $j\ge0$.
\end{lemma}
\begin{proof}
The convex combination of two upper sections at levels $t,u$ belongs to the upper section at the interpolated level. Brunn--Minkowski and the arithmetic-geometric mean inequality imply log concavity of their volumes. The function $\log S$ has nonincreasing increments where finite and $\log S(0)=0$, proving the assertion including vanishing tails by monotonicity.

Integrate the inequality in both arguments over the positive quadrant. The left side integrates to $\int_0^\infty tS(t)\dd t=\EE Z^2/2$. The right side gives $(\EE Z)^2$. Markov's inequality gives $S(2)\le1/2$, and iteration proves the last assertion.
\end{proof}

In particular $\widehat\mu(\max W_{ij}>\log^2 k)\to0$. The following covariance bound uses the full permutation symmetry of equilibrium, independently of the starting point of the process.

\section{The spectral scale}

\begin{lemma}\label{lem:gap}
The Poincar\'e constant on $k\B$ is $O(\log k)$ and on $\B$ it is $O(\log k/k^2)$.
\end{lemma}
\begin{proof}
Let $v=\V Z\le1$. The covariance between distinct cells sharing a row is $-v/(k-1)$ by the fixed row sum. The column case agrees. For different rows and columns the same sum constraint gives $v/(k-1)^2$.

For $w\in V$, the sum of the other entries of its row is $-w_{ij}$, as is the corresponding column sum. The sum over entries in neither the row nor column is $w_{ij}$. Applying the covariance matrix to $w$ therefore gives
\[
 v\left(1+\frac{2}{k-1}+\frac1{(k-1)^2}\right)w
 =\frac{k^2v}{d}\,w .
\]
This scalar is positive since the polytope has relative interior, and at most four.

Translate to the center and rescale to isotropic position in $V$. The uniform law is log concave. Klartag \cite[Theorem 1.2]{klartag} bounds the inverse Cheeger constant by $O(\sqrt{\log d})$ in dimension $d\ge2$. The Cheeger inequality and rescaling give the first bound. The one-dimensional case can be absorbed in the constant. The second bound is obtained by dividing lengths by $k$.
\end{proof}

Thus the gap times either mixing time grows at least as fast as $k/\log k$ up to a constant.

\chapter{A finite set of past times}\label{ch:grid}
\section{The one-dimensional optimization}

We develop the two interval estimates from Chapter~5. Their shared input is a finite collection of Brownian increments, each ending at the same observation time. The length of an increment will be chosen separately for each entry.

Let $Z$ be a scalar Brownian motion of variance rate two. Given $c>0$, let $F$ be a finite subset of the nonnegative rationals containing zero and at least one positive time. Put
\begin{align*}
 h&=\max F,&
 f&=\EE\max_{a\in F}(Z(a)-ca),\\
 p_a&=\PP\{a\text{ maximizes }Z(b)-cb,\ b\in F\},&
 \ell&=\sum_{a\in F}a p_a.
\end{align*}
The maximizing index is unique almost surely. All probabilities $p_a$ are positive since the joint Gaussian density at the distinct positive times is strictly positive. In particular $\ell>0$.

\begin{lemma}\label{lem:grid}
For every $r<1/c$ we can choose $F$ with $f>r$. For this choice, if $a_*$ is the maximizing index, then
\[
 \EE Z(a_*)=f+c\ell .
\]
\end{lemma}
\begin{proof}
The process $\exp(cZ(t)-c^2t)$ is a martingale. Stop when $Z(t)-ct$ reaches $y>0$ or $-b<0$. The stopped process is bounded and the stopping time is finite almost surely. The probability of hitting the upper level first is
\[
 \frac{1-e^{-cb}}{e^{cy}-e^{-cb}}.
\]
Sending $b$ to infinity gives the tail $e^{-cy}$ of the supremum. Its expectation is $1/c$. Increase finite sets to a countable dense set in $[0,\infty)$ containing zero. Continuity and monotone convergence give the first assertion. The second follows by adding the penalty back at the selected index.
\end{proof}

\fig{\begin{tikzpicture}[xscale=1.35,yscale=1.15]
\draw[->](-.1,0)--(6.5,0)node[right]{$a$};
\draw[->](0,-.9)--(0,2.95);
\draw[navy!60] plot coordinates{(0,0)(.4,-.3)(.8,.7)(1,.35)(1.4,.45)(2,1.8)(2.6,1.4)(3,2.35)(3.3,1.8)(4,2)(4.5,1.4)(5,2.6)(5.5,2)(6,1.5)};
\draw[rust,dashed](0,0)--(6,2.4);
\foreach \a/\b in {0/0,1/.35,2/1.8,3/2.35,4/2,5/2.6,6/1.5}{\fill[navy] (\a,\b) circle (1.5pt);}
\draw[sea,very thick,<->](3,1.2)--(3,2.35);
\node[sea,above] at (3,2.35){$a_*$};\node[rust] at (5.85,2.7){$ca$};
\end{tikzpicture}}{Illustrative increments on a finite grid. The selected index maximizes height above the penalty line. Only the values at the marked times enter the optimization.}

\section{Backward increments}

Fix a grid spacing $\rho>0$ for which $1$ and all elements of $F$ are integer multiples of $\rho$. The endpoints $v$ will lie on this grid in $[h+1,3k]$. For any process $U$ we abbreviate
\[
 U_a=U(v)-U(v-a).
\]
For each fixed $v$ the vector $(A_{ij,a})_{a\in F}$ has the distribution of $(Z(a))_{a\in F}$. This follows from the independent increments of Brownian motion on disjoint subintervals, read in reverse order. The observation time must be deterministic for this assertion.

We will establish estimates at all grid points before selecting an interval. There are only $O_F(k)$ grid points, where the spacing has been fixed along with $F$. Dependence between successive windows is harmless in union bounds.

Nonnegativity and \eqref{eq:sk} give, for every cell and length,
\begin{equation}\label{eq:basic}
 Y_{ij}(v)\ge B_{ij,a}-R_{i,a}-C_{j,a}+G_a .
\end{equation}
Indeed the omitted terms are the earlier entry and the increment of its own push. This is a pathwise inequality. The length on its right can depend on the realization of the entire process.

\section{Summation on an interval}

For a microscopic interval $J=[u,t]\subset[0,3k]$ write $L=t-u$ and $\Delta_J U=U(t)-U(u)$ in this and the next four chapters. The grid points used on $J$ are
\[
 \mathcal V_J=\rho\Z\cap[u+h+1,t].
\]
Their number $N_J$ satisfies $L-h-1-\rho\le\rho N_J\le L+\rho$. In particular, the loss at the ends is bounded independently of $k$.

\begin{lemma}\label{lem:overlap}
If $U$ is continuous and nondecreasing, then for any subset $\mathcal W$ of $\mathcal V_J$ and $a\in F\cup\{h+1\}$,
\[
 \rho\sum_{v\in\mathcal W} U_a\le a\Delta_J U .
\]
For $T>0$ the grid points with $G_{h+1}>T$ have total weight at most $(h+1)\Delta_J G/T$, each point receiving weight $\rho$.
\end{lemma}
\begin{proof}
Write every increment as the integral of the indicator of $(v-a,v]$ against the Stieltjes measure of $U$. Each point belongs to at most $a/\rho$ such intervals. The second assertion follows by applying the first to $G$.
\end{proof}

\fig{\begin{tikzpicture}[scale=.95]
\draw[->] (0,0)--(10,0);
\foreach \i in {0,...,9}{\draw (\i,.08)--(\i,-.08);}
\foreach \i in {0,...,5}{\draw[thick,sea] (\i+.01,.4+.32*\i)--(\i+3,.4+.32*\i);
\draw[sea,fill=white] (\i,.4+.32*\i)circle(.06);
\fill[sea] (\i+3,.4+.32*\i)circle(.06);}
\draw[rust,dashed](4.5,0)--(4.5,2.3);
\node[above] at (4.5,2.3){\small multiplicity 3};
\end{tikzpicture}}{A window of length $3\rho$ counts each increment at most three times. The inequality is unchanged if a random subset of windows is discarded.}

The local version involving $\Delta_J G$ will be important after the comparison time. Bounding this increment by $G(3k)$ is adequate for intervals of order $k$, but would give an error too large on shorter intervals.

\chapter{Reflection averaged over the table}\label{ch:global}
\section{Uniformity in the corrections}

Fix $b,m$ as in Proposition~\ref{prop:B}. Choose $0<c<(1-b/m)^{-1}$ and $F$ with $f>1-b/m$. At a grid point put
\[
 D_{ij}=\max_{a\in F}\{B_{ij,a}-R_{i,a}-C_{j,a}+G_a\}.
\]
These numbers lie in $[0,Y_{ij}(v)]$. Let a bar denote the average over all $k^2$ cells.

\begin{lemma}\label{lem:global}
With an error tending to zero in probability, uniformly in the grid point and starting state,
\[
 \overline D\ge f+c\ell-\sum_{a\in F}p_a G_a-\op(1).
\]
\end{lemma}

\begin{proof}
We give a concentration argument that keeps the corrections free until the end. Replace the increments $R_{i,a},C_{j,a},G_a$ by arbitrary deterministic arrays $r_{ia},c_{ja},g_a$ in $[0,5k^2]$. Denote by $D^0$ the corresponding maximum using the raw Brownian matrix $A$ in place of $B$.

At a fixed grid point the cells of $D^0$ are independent. As a function of the independent standard normal increments used to construct the path of one cell on $F$, its maximum is $\sqrt{2h}$-Lipschitz. Indeed the linear functional at length $a$ has norm $\sqrt{2a}$, and the maximum preserves the common Lipschitz bound. The average has Lipschitz constant $\sqrt{2h}/k$ by Cauchy--Schwarz. The Gaussian concentration inequality therefore gives
\[
 \PP\{|\overline {D^0}-\EE\overline {D^0}|>k^{-1/4}\}
 \le 2\exp(-k^{3/2}/(4h)).
\]
There are $(2k+1)|F|$ parameters. A mesh of size $1/k$ in their box has logarithmic cardinality $O_F(k\log k)$. The union bound still tends to zero after inclusion of all grid points. The maximum changes by at most $3/k$ under rounding of the parameters, as does its expectation.

For the projected path, the maximum over cells, grid points and lengths of $|A_{ij,a}-B_{ij,a}|$ tends to zero in probability by the variance estimate in Chapter~\ref{ch:brown}. On $G(3k)\le5k$ each row and column increment is at most $5k^2$. We may therefore substitute the actual random corrections into the uniform deterministic estimate. There is no conditioning on the event bounding $G$.

For a deterministic vector $w=(w_a)$ define
\[
 \Phi(w)=\EE_Z\max_{a\in F}(Z(a)-w_a).
\]
The expectation here always uses a fresh scalar Brownian motion. The function is convex. The average of the correction vectors $R_{i,a}+C_{j,a}-G_a$ is $G_a$. Jensen's inequality gives
\[
 \overline D\ge\Phi((G_a)_a)-\op(1).
\]
Evaluating the maximum at the index selected by $Z(a)-ca$ gives the asserted lower bound by Lemma~\ref{lem:grid}.
\end{proof}

\section{How much of a table can fit in the increments?}

On an interval where $M\le m$, every cell is at most $km$. Since $Y-D$ is nonnegative entrywise,
\[
 Y_{ij}^2\le km(Y_{ij}-D_{ij})+Y_{ij}D_{ij}.
\]
Averaging and using $\overline Y=1$ yields
\[
 \overline D\le 1-Q(v/k)/m+
 \frac{\max_{ij}D_{ij}}{km}.
\]
The term involving $Q$ is essential. Discarding it gives a lower bound on global reflection which is independent of any concentration of mass.

Write $U_k=\max_{ij,v,a}|B_{ij,a}|$ over the finite grids. Then $U_k=\Op(\sqrt{\log k})$ and
\[
 \max_{ij}D_{ij}\le U_k+G_h.
\]
A large $G_h$ is allowed. Only its average over the observation points is needed.

\section{Proof of Proposition~\ref{prop:B}}

Take $J=kI$ with $L=k|I|\ge k\lambda$. Lemma~\ref{lem:overlap} gives
\[
 \rho\sum_{\mathcal V_J} G_h\le h\Delta_J G\le5hk
\]
on an event of probability tending to one. Hence the last term in the upper bound on $\overline D$ has average $\op(1)$, uniformly over the specified intervals. On an interval satisfying the conditions of the proposition, combine the two estimates to obtain
\[
 \ell\,\Delta_J G
 \ge \rho N_J\{f+c\ell-(1-b/m)-\op(1)\}.
\]
Here the left side bounds the sum of the weighted increments by Lemma~\ref{lem:overlap}. Divide by $L\ell$ and use $\rho N_J/L\to1$. The bound is strictly larger than $c$ with high probability. Choosing $c$ within the prescribed tolerance of the desired rate finishes the proof. \hfill$\square$

\flathead{Why the argument is global.}
A uniform mesh with $O(k)$ parameters costs $\exp(O(k\log k))$. Averaging $k^2$ independent cells pays for this cost. For a single row the same mesh would allow one free correction for each of its $k$ observations. The next chapters replace that use of concentration.

\chapter{Replacing the noise of one row}\label{ch:copy}
\section{The dependence to be removed}

Fix the target row $i$ and an endpoint $v$. Write $u=v-h$. For column $j$ select
\[
 a_j=\arg\max_{a\in F}\{A_{ij,a}-ca\}.
\]
Use a fixed rule for ties. Across the columns the $a_j$ are independent with common probabilities $p_a$. But the column force $C_{j,a}$ depends on the entire path, including the noise of the selected cell. A replacement of the indicator $\one_{\{a_j=a\}}$ by $p_a$ inside a sum weighted by $C_{j,a}$ needs justification.

We construct a proxy for every difference $C_{j,a}-C_{l,a}$. The proxy is independent of the noise used to choose the lengths. Its accuracy will be certified on most pairs after the concentration estimate is available.

\section{The coupled paths}

Replace the increments of row $i$ of $A$ on $[u,v]$ by an independent Brownian row of the same variance rate. Project the modified noise and solve the reflected equation starting at $Y(u)$. Write $Y'$ for the new path in this window.

For a fixed start let $\mathcal H_{iv}$ be the completed sigma-field generated by the original driving path through $u$, the raw increments of rows other than $i$ on $[u,v]$, and the independent replacement increments on that interval. This is distinct from the increasing filtration used in the martingale estimate below. The solution $Y'$ is measurable with respect to this information, whereas the original increments in row $i$ on the window are independent of it. We use a separate copy for each pair $(i,v)$. We never condition on the collection of all copies.

\fig{\begin{tikzpicture}[xscale=.93,yscale=.64]
\fill[navy!9](0,0)rectangle(4,4);
\fill[sea!12](4,0)rectangle(10,4);
\fill[rust!24](4,1)rectangle(10,2);
\draw[navy](0,0)rectangle(10,4);
\draw[navy,dashed](4,-.25)--(4,4.4);
\node at (2,2.5){\small history};
\node at (7,3){\small unchanged rows};
\node at (7,1.5){\small original row $i$};
\node[below] at (4,0){$u$};\node[below] at (10,0){$v$};
\draw[sea,->,thick](7,-1.5)--(7,.95);
\node[below] at (7,-1.5){\small independent row};
\end{tikzpicture}}{The only original increments left unrevealed in $\mathcal H_{iv}$ are in the shaded row of the current window. The preceding unit interval is part of the history.}

\begin{lemma}\label{lem:copy}
With probability tending to one, for all copies simultaneously,
\[
 \sup_{u\le w\le v}|Y'(w)-Y(w)|^2\le k^{3/2}.
\]
\end{lemma}
\begin{proof}
For this estimate reveal both driving noises progressively. Let $E_i$ be the orthogonal projection onto the entries of row $i$. The difference of the projected noises has covariance rate $S=4\Pi E_i\Pi$, whence $\tr S\le4k$ and $\|S\|_{\rm op}\le4$.

Set $U=Y'-Y$. The contribution of reflection to the differential of the squared distance is nonpositive. In the cell representation the relevant inner product is
\[
 \langle U,\Pi(\dd L'-\dd L)\rangle
 =-\sum_{r,j}(Y_{rj}\dd L'_{rj}+Y'_{rj}\dd L_{rj}).
\]
Thus for a continuous martingale $M$ starting at zero at $u$,
\[
 |U(w)|^2\le 4k(w-u)+M(w),\qquad
 \dd[M]_w\le16|U(w)|^2\dd w .
\]
Stop when $|U|^2$ first reaches $b=k^{3/2}$ or the window ends. The stopped quadratic variation is at most $16hb$. For $b>4kh$ the exponential martingale inequality bounds the probability of reaching $b$ by
\[
 \exp\!\left(-\frac{(b-4kh)^2}{32hb}\right).
\]
There are $O_F(k^2)$ copies. A union bound proves the lemma.
\end{proof}

\section{Entrywise consequences}

Put $\xi=k^{-1/10}$. On the event of Lemma~\ref{lem:copy}, in any one copy, the number of cells where the difference exceeds $\xi$ at any of the finitely many observation times $v-a$ is at most
\[
 |F|k^{3/2}\xi^{-2}=|F|k^{17/10}.
\]
We can therefore afford to use only a small fixed fraction of the entries to estimate column differences. The estimate does not locate the cells with large error. A counting argument is required before averaging over the selected rows.

There is a second uniform approximation. With high probability the oscillation of each component of $B-A$ on each of the enlarged windows $[u-1,v]$ is at most $\xi$. By the Brownian maximum inequality, the failure probability is at most
\[
 C_F k^3\exp(-c_F k^{4/5}).
\]
It suffices to bound deviations from the left endpoint by $\xi/2$. Control between observation points is needed to establish absence of reflection on a full interval.

\chapter{Recovering column differences}\label{ch:median}
\section{Selecting rows using only raw increments}

Fix $T>0$ and $K>10T$. The letter $K$ in this chapter is a scalar threshold. We will require accuracy only when $G_{h+1}\le T$. In this case call a column good if $C_{j,h+1}\le K$. Let $S$ be the set of good columns. The fraction outside $S$ is at most $T/K$. At most $Tk/K$ rows have $R_{r,h+1}>K$.

For each pair of different columns $j,l$ select rows $r\ne i$ for which both $q=j,l$ satisfy
\begin{align}
 A_{rq}(u)-A_{rq}(u-1)&>10K,\label{eq:rise}\\
 \sup_{u\le w\le v}|A_{rq}(w)-A_{rq}(u)|&\le K.\label{eq:hold}
\end{align}
Write $S_{jl}$ for these rows. The selection does not use the good column test. It is measurable with respect to $\mathcal H_{iv}$.

The one-row probability $p$ of this event is a strictly positive constant depending on $K,h$. Positivity follows from the Gaussian tail, the Brownian small-ball probability, independence across columns and independence of the two time intervals. The constant can be very small. We fix it before passing to large $k$.

\begin{lemma}\label{lem:matching}
With high probability, simultaneously for all $i,v$ and column pairs, $|S_{jl}|\ge pk/2$. Furthermore for every set $E$ of at most $k/10$ rows, all but $O(k^{3/2})$ unordered pairs satisfy
\[
 |S_{jl}\cap E|<|S_{jl}|/3 .
\]
The exceptional pairs may depend on $E,i,v$.
\end{lemma}
\begin{proof}
For a fixed pair the count is binomial with parameters $k-1,p$. Exponential concentration and a union bound over polynomially many choices give the first assertion.

For fixed $E$, the mean number selected from $E$ is at most $pk/10$. A pair fails the second assertion only if the total count is below $pk/2$ or the count from $E$ is at least $pk/6$. The probability is at most $\exp(-c_p k)$ for all sufficiently large $k$.

Events for disjoint pairs are independent since the tests use raw Brownian coordinates in disjoint columns. For $m=\lceil\sqrt k\rceil$, the probability of any choice of $i,v,E$ and a matching of $m$ failing pairs is bounded by
\[
 C_F k^2\,2^k k^{2m}\exp(-c_p km)=o(1).
\]
If no such matching exists, the endpoints of a maximal matching of failing pairs cover all the failing edges. Fewer than $2m$ vertices cover at most $2mk$ edges. This proves the assertion for all $E$ at once.
\end{proof}

\fig{\begin{tikzpicture}[scale=.93]
\foreach \j in {1,...,8}{\node[circle,draw=navy,inner sep=2pt](n\j) at (1.28*\j,0){\small \j};}
\foreach \i/\j in {1/2,2/4,2/5,3/6,6/7,6/8}{
\draw[navy!50] (n\i) to[bend left=37] (n\j);}
\draw[rust,very thick](n2) to[bend left=37](n4);
\draw[rust,very thick](n6) to[bend left=37](n8);
\end{tikzpicture}}{A graph of failing pairs. Disjoint edges have independent selection tests for a fixed excluded set. Endpoints of a maximal matching meet every edge.}

\section{The median estimator}

For each $a\in F$ and $r\in S_{jl}$ form
\[
 Z_{r,jl,a}=(A_{rj,a}-Y'_{rj,a})-(A_{rl,a}-Y'_{rl,a}).
\]
Here $Y'_{rj,a}$ denotes an increment. Take the median over $r$ and clip it to $[-K,K]$. Call the result $P_{jl,a}$, using zero for an empty set or a diagonal pair and the mean of the two central values for even sample size. Every $P_{jl,a}$ is $\mathcal H_{iv}$-measurable.

Why take a median across rows? The same column difference is visible in every row where both cells remain positive and the copy is accurate. A row where one cell touches zero can contribute an unknown push of its own. We cannot screen for such rows using the original path without consulting the noise we set aside. A strict majority of accurate readings suffices, even if all the other errors point in the same direction.

\begin{lemma}\label{lem:med}
Uniformly over $i,v$ satisfying $G_{h+1}\le T$, with probability tending to one,
\[
 k^{-2}\sum_{j,l\in S}
 |P_{jl,a}-(C_{j,a}-C_{l,a})|=o(1)
 \qquad(a\in F).
\]
The error can be bounded by $6\xi+O_{F,K}(k^{-3/10})$.
\end{lemma}

\begin{proof}
Take $E$ to consist of the rows whose push over the enlarged window exceeds $K$. The uniformity of Lemma~\ref{lem:matching} permits this choice. Fix a good pair for which fewer than a third of the selected rows belong to $E$.

For a selected row outside $E$, \eqref{eq:rise} and the projection error give
\[
 Y_{rq}(u)\ge10K-\xi-2K,\qquad q=j,l.
\]
The entry was nonnegative at $u-1$ and both its own push and the overall correction have a favorable sign. Throughout $[u,v]$, \eqref{eq:hold} and the same bounds allow a further loss of at most $3K+\xi$. Both entries stay positive. Their own pushes vanish on this window in the sense of having zero increment.

In the original path, the difference of the two quantities $A_{rq,a}-Y_{rq,a}$ is therefore $C_{j,a}-C_{l,a}$ up to $2\xi$. The common terms $R_{r,a}$ and $G_a$ cancel. Replacing the path by the copy costs at most $4\xi$ whenever both cells pass the entrywise test of Chapter~\ref{ch:copy} at all endpoints.

Each failed cell test can affect at most $2k$ ordered column pairs in its row. Summing over failed cells gives $O_F(k^{27/10})$ row-pair incidences. For at most $O_{F,p}(k^{17/10})$ ordered pairs can these failures account for at least a sixth of the selected rows, since $|S_{jl}|\ge pk/2$. Add the exceptions of Lemma~\ref{lem:matching}.

On all remaining good pairs a strict majority of the sample is within $6\xi$ of the true difference. This difference lies in $[-K,K]$ by monotonicity. Clipping cannot increase the error. On the exceptional good pairs the error is at most $2K$. Averaging proves the estimate.
\end{proof}

The proof deliberately uses two distinct operations. The statistic is constructed for every pair without looking at the original row noise in the window. Its error is certified for a random set of pairs. The certification event need not be independent of that noise.

\chapter{The estimate for a single row}\label{ch:row}
\section{Centering the selected lengths}

Continue with the notation of the previous chapters. For fixed $a$ let
\[
 w_{ja}=\one_{\{a_j=a\}}-p_a .
\]
Conditional on $\mathcal H_{iv}$, these are independent and centered as $j$ varies. The statistic involving all column pairs satisfies
\[
 \PP\left\{\left|k^{-2}\sum_{jl}w_{ja}P_{jl,a}\right|>z
 \ \middle|\ \mathcal H_{iv}\right\}
 \le 2e^{-2kz^2/K^2}.
\]
In particular, the $k^2$ terms here give only $k$ independent choices. Given $\mathcal H_{iv}$ the sum is
\[
 \sum_j w_{ja} b_j,\qquad b_j=k^{-2}\sum_l P_{jl,a}.
\]
Restricting the inner sum to $l\in S$ at this stage could make $b_j$ depend on the very row that determines $w_{ja}$. This explains the order of concentration and removal of columns.

Indeed for each $j$ the coefficient of $w_{ja}$ has absolute value at most $K/k$. The conditional version of Hoeffding's inequality applies. Taking $z=k^{-1/4}$ gives a simultaneous $\op(1)$ bound after a union bound over the cells under consideration, the grid points, and any fixed finite list of thresholds.

The same uniformity holds for the following three estimates:
\begin{align}
 \hat p_a:=k^{-1}\sum_j\one_{\{a_j=a\}}&=p_a+\op(1),\label{eq:freq}\\
 k^{-1}\sum_j B_{ij,a_j}&=f+c\ell+\op(1),\label{eq:gain}\\
 k^{-1}\sum_j\max_{a\in F}|B_{ij,a}|^2&=\Op(1).\label{eq:second}
\end{align}
For the raw noise the summands in each row are independent with exponential moments near zero, since $F$ is finite. Chernoff bounds at each fixed tolerance suffice. The uniform projection estimate transfers the last two statements to $B$. The bound in \eqref{eq:second} holds with a fixed constant outside events of probability tending to zero.

\section{Removing the large columns}

Now restrict to grid points with $G_{h+1}\le T$. Put $e=1-|S|/k$. Dropping all pairs with at least one bad column from the centered sum costs at most $2Ke$. Lemma~\ref{lem:med} and $|w_{ja}|\le1$ then imply
\begin{align*}
 \bigg| (1-e)k^{-1}\sum_{j\in S}w_{ja} C_{j,a}
 &-\left(k^{-1}\sum_{j\in S}w_{ja}\right)
 \left(k^{-1}\sum_{l\in S} C_{l,a}\right)\bigg|\\
 &\le 2Ke+\op(1).
\end{align*}
The second product has absolute value at most $(e+\op(1))T$ by \eqref{eq:freq}. As $e\le T/K<1/10$, we obtain
\begin{equation}\label{eq:weighted}
 \left|k^{-1}\sum_{j\in S}w_{ja} C_{j,a}\right|
 \le 4Ke+\op(1).
\end{equation}
The use of all pairs before restriction avoids conditioning on the random set $S$.

\begin{lemma}[A choice of threshold]\label{lem:dyad}
Let $K_j=2^j K_0$ for $0\le j<J_0$, with $K_0>10T$. For each grid point under consideration one can choose a threshold from this list with $Ke\le2T/J_0$.
\end{lemma}
\begin{proof}
For each column with increment $z=C_{l,h+1}$, the sum of the thresholds strictly below $z$ is at most $2z$. Hence
\[
 \sum_{j<J_0}K_j e(K_j)
 =k^{-1}\sum_l\sum_{j:K_j<C_{l,h+1}} K_j
 \le 2G_{h+1}\le2T .
\]
Take a term no larger than the average.
\end{proof}

The number of thresholds is fixed before taking $k$ to infinity. Their maximum may be large, so the positive selection probability in Chapter~\ref{ch:median} can be extremely small. No lower bound on it uniform in the list length is used.

\section{One observation time}

\begin{lemma}\label{lem:one}
Fix $F,c,T$ and $\eta>0$. With probability tending to one, at every observation point with $G_{h+1}\le T$, for every row $i$ and every column $l$,
\[
 1-\frac{Y_{il}(v)}k
 \ge f+c\ell-\sum_a\hat p_a R_{i,a}-\eta .
\]
The same assertion holds with rows and columns exchanged.
\end{lemma}

\begin{proof}
Choose the finite list in Lemma~\ref{lem:dyad}. We can impose \eqref{eq:weighted} and all preceding estimates simultaneously before selecting a threshold. Use $S'=S\setminus\{l\}$ and $q_0=e+1/k$. Apply \eqref{eq:basic} with the selected length $a_j$ for every $j\in S'$, sum and divide by $k$. The left side is bounded above by $1-Y_{il}(v)/k$. We account separately for the four terms on the right.

\flathead{Noise.}
The loss from discarded columns is at most a fixed constant times $\sqrt{q_0}$ by \eqref{eq:second}. Thus \eqref{eq:gain} gives a lower bound $f+c\ell-O_F(\sqrt{q_0})-\op(1)$.

\flathead{Row.}
The penalty from $R_i$ is at most $\sum_a\hat p_a R_{i,a}$ by nonnegativity. No bound on the size of this particular row push is needed.

\flathead{Column.}
We may enlarge $S'$ to $S$ for an upper bound on the penalty. At each length split the selecting indicator into $p_a+w_{ja}$. The constant part contributes at most $p_aG_a$. The remaining sum is controlled by \eqref{eq:weighted}, with total cost $O_F(Ke)+\op(1)$.

\flathead{Overall average.}
By the frequency estimate the full sum divided by $k$ is $\sum_a p_a G_a+\op(1)$ since $G_a\le T$. Discarding columns costs at most $Tq_0$. This cancels the principal part of the column penalty.

The total error can be made smaller than $\eta$ with probability tending to one by first taking $J_0$ sufficiently large for these fixed parameters, then increasing $k$. Transposing the construction yields the column version on an event of the same probability.
\end{proof}

\section{An interval inequality with an explicit loss}

The following form retains the cost of discarding times with a large total push. It also treats intervals whose microscopic length is bounded.

\begin{lemma}\label{lem:cost}
Fix $0\le x<1$, $0<c<(1-x)^{-1}$ and $\theta>0$. There is a finite constant $C=C(x,c,\theta)$ such that with probability tending to one the following holds on every microscopic interval $J=[u,t]\subset[0,3k]$. If $Y_{il}\ge kx$ throughout $J$, then
\[
 \min(\Delta_J R_i,\Delta_J C_l)
 \ge c(t-u)-C-\theta\Delta_J G .
\]
The event works for every choice of $i,l$.
\end{lemma}

\begin{proof}
We fix the grid first, then the tolerances, then the cutoff $T$ on the total push and finally the finite list of column thresholds. All are fixed before $k$ tends to infinity.

Choose $F$ with $f>1-x$. Choose a small $\eta>0$ and then $\zeta>0$ so that
\[
 f+c\ell-\eta-(1-x)>(1+\zeta)c\ell.
\]
On the event in \eqref{eq:freq} we may assume $\hat p_a\le(1+\zeta)p_a$ at every grid point, since all $p_a$ are fixed positive numbers. This relative bound avoids multiplying an additive error by a possibly large row increment. Lemma~\ref{lem:one} consequently gives
\[
 \sum_a p_a R_{i,a}\ge c\ell
\]
at each retained point of $\mathcal V_J$. The threshold $T$ used for retention is chosen so large that $c(h+1)/T\le\theta$ and is kept fixed in that lemma.

Multiply by $\rho$ and sum over retained points. The sum is at most $\ell\Delta_J R_i$ by the overlap bound. Their total weight is at least
\[
 t-u-h-1-\rho-(h+1)\Delta_J G/T.
\]
The same calculation applies to $C_l$. Dividing by $\ell$ gives the claim with $C=c(h+1+\rho)$ even when the displayed lower bound is negative.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:A}]
Take $c$ below the desired rate by less than half the prescribed tolerance. For $J=kI$, divide Lemma~\ref{lem:cost} by $k|I|$. On $G(3k)\le5k$ the two error terms are bounded by
\[
 C/(k\lambda)+5\theta/\lambda.
\]
First choose $\theta$ small, then take $k$ large. This order permits $C$ to depend on $\theta$.
\end{proof}

\chapter{Two moving barriers}\label{ch:compare}
\section{One-sided increments}

We work with the time $s=v/k$ until the end of this chapter. Define
\[
 y_{ij}(s)=Y_{ij}(ks)/k,\quad
 r_i(s)=R_i(ks)/k,\quad c_j(s)=C_j(ks)/k
\]
and $g(s)=G(ks)/k$. Recall that $M=\max y_{ij}$, $Q=q(ks)/k$ and $H=M+Q/2$. We use $\Delta$ for an increment over a common interval of $s$ whenever the endpoints are clear.

By Lemma~\ref{lem:ito},
\begin{equation}\label{eq:Q}
 \Delta Q/2=\gamma\Delta s-\Delta g+
 \frac{N(ks_2)-N(ks_1)}{2k}.
\end{equation}
In particular $\Delta Q\le2\Delta s+\op(1)$ on all subintervals of $[0,1/2]$ at once. On a subinterval where a fixed cell is positive in the open interval, there is no increment of its own push, even if it vanishes at an endpoint. Adding the energy identity to its equation gives
\begin{equation}\label{eq:cell}
 \Delta(y_{ij}+Q/2)=\Delta s-\Delta r_i-\Delta c_j+\op(1).
\end{equation}
The error is bounded by a common random quantity tending to zero in probability by Chapter~\ref{ch:brown} and $\gamma\to1$.

\begin{lemma}
Simultaneously on all subintervals of $[0,1/2]$,
\[
 \Delta H\le\Delta s+\op(1).
\]
\end{lemma}
\begin{proof}
Take an entry attaining the maximum at the terminal time. If it has no zero, \eqref{eq:cell} and its initial upper bound by $M$ suffice. Otherwise apply \eqref{eq:cell} from its last zero. At that zero its value plus $Q/2$ is at most the initial $Q/2$ plus the elapsed time and the error from \eqref{eq:Q}. Only two error bounds have been used even if the identity of the largest entry changes many times.
\end{proof}

\section{Choosing the comparison}

At the putative point of contact with a smooth envelope, suppose $M$ is close to $a$ and $Q$ is close to $a^2$, with $0<a<1$. The row and column estimates suggest that the rate of change of $H$ cannot exceed $1-2/(1-a)$. The global estimate suggests that the corresponding upper rate for $Q$ is $2-2/(1-a)$.

Both expressions agree with the derivatives of $z+z^2/2$ and $z^2$ when $z=a$ and $z'=-1/(1-z)$. The solution decreasing from one is $1-\sqrt{2s}$. We need a strict inequality for a first-contact argument. For $0<\delta<1$ introduce
\[
 z=1+\delta-\sqrt{2s},\quad
 U=z+z^2/2,\qquad W=z^2.
\]
The shift changes the derivative at a prescribed height and leaves positive slack at time zero.

\tab{\begin{tabular}{lll}
\toprule
Quantity&Rate forced at contact&Barrier derivative\\\midrule
$H$&$-(1+a)/(1-a)$&$-(1+a)/(1+\delta-a)$\\
$Q$&$-2a/(1-a)$&$-2a/(1+\delta-a)$\\\bottomrule
\end{tabular}}{The rate forced by reflection is strictly smaller in each row for $0<a<1$. The proof uses interval averages because the reflection measures need not have densities in time.}

\section{Fixing successful paths}

\begin{proof}[Proof of Proposition~\ref{prop:curve}]
It suffices to prove the result for $0<\delta<1$ because the proposed bounds increase with $\delta$. Suppose the probability of contact stays bounded below along a sequence of starting points and dimensions. Enumerate all uses of Propositions~\ref{prop:A} and \ref{prop:B} with rational thresholds, positive rational minimum lengths and positive rational tolerances. Choose a subsequence so that the first $j$ requirements and the one-sided and identity errors bounded by $1/j$ hold with failure probability smaller than half the assumed contact probability at stage $j$.

Choose one path at each stage satisfying these requirements and exhibiting contact. We now have a deterministic sequence of continuous functions on which every fixed rational requirement eventually holds. In particular the estimates hold on intervals selected from the path, provided their lengths have a fixed positive lower bound. No interchange of a limit over shrinking windows with the dimension limit is used.

Let $t_k$ denote the first time either $H=U$ or $Q=W$. Initially both inequalities are strict. The deterministic bounds $H\le3/2$ and $Q\le1$ imply $t_k\ge\delta^2/2$. Pass to a subsequence on which the contact type is fixed and
\[
 t_k\to t\in[\delta^2/2,1/2],\qquad
 a=z(t)\in[\delta,1].
\]
If both touch we may use either type. For a fixed length $0<l<t/2$ take $I_k=[t_k-l,t_k]$ for sufficiently large $k$. The increment of the touching quantity over $I_k$ is at least the increment of its barrier. For either touching quantity $Z$ and its barrier $B_0$ this gives
\[
 \liminf_{l\downarrow0}\liminf_{k\to\infty}
 \frac{Z(t_k)-Z(t_k-l)}{l}\ge B_0'(t).
\]
Only the barrier needs a left derivative. The inner limit inferior is taken at fixed positive $l$.

\flathead{Contact of $H$.}
Fix a terminal maximizing cell $(i,j)$, which may depend on $k$. At the terminal time $y_{ij}\ge z(t_k)$. Read \eqref{eq:cell} backwards from $t_k$ to the last zero in $I_k$ or to the left endpoint if no zero occurs. At every time $w$ on this part of the interval,
\begin{align*}
 y_{ij}(w)&\ge U(t_k)-l-Q(w)/2-o(1)\\
 &\ge U(t_k)-l-W(w)/2-o(1)\\
 &\ge a-O_\delta(l)-o(1).
\end{align*}
The last estimate uses bounded derivatives away from zero. If there were a last zero, this lower bound there would be positive for sufficiently small fixed $l$ and large $k$. Thus the inequality is valid throughout $I_k$.

For each rational $0<x<a$, we may take $l$ so small that Proposition~\ref{prop:A} applies to this cell on the entire interval. At the initial time of $I_k$, $H$ dominates the selected cell plus $Q/2$. Therefore
\[
 \limsup_{k\to\infty}\frac{\Delta H}{l}
 \le 1-\frac2{1-x}.
\]
Here and below arbitrarily small rational tolerances have been used. Send $l$ to zero and then $x$ up to $a$. When $a<1$ the upper bound becomes
\[
 -\frac{1+a}{1-a}<-\frac{1+a}{1+\delta-a}=U'(t).
\]
For $a=1$ the upper bound tends to minus infinity. Both cases contradict contact.

\flathead{Contact of $Q$.}
For every $w\in I_k$ the one-sided increment bound and the constraint on $H$ give
\begin{align*}
 Q(w)&\ge W(t_k)-2l-o(1),\\
 M(w)&\le U(w)-W(t_k)/2+l+o(1)\\
 &\le a+O_\delta(l)+o(1).
\end{align*}
Choose rational $0<b<a^2$ and $m>a$. For $l$ sufficiently small and fixed, Proposition~\ref{prop:B} and \eqref{eq:Q} imply
\[
 \limsup_{k\to\infty}\frac{\Delta Q}{l}
 \le 2-\frac2{1-b/m}=-\frac{2b}{m-b}.
\]
Let $l$ decrease to zero and then $b\uparrow a^2$, $m\downarrow a$. For $a<1$ the result is $-2a/(1-a)$, strictly below $W'(t)$. For $a=1$ it is unbounded below. This eliminates the remaining possibility of contact.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:vanish}]
At $s=1/2$ we have $z=\delta$. The two barriers give $M\le H<\delta+\delta^2/2$ with probability tending to one. Choose $\delta$ small enough for the given tolerance. The scaling identity $Y(k/2)/k=X(1/(2k))$ gives the assertion.
\end{proof}

\chapter{Reducing the maximum to logarithmic size}\label{ch:small}
\section{Using the cost of discarded times}

The interval estimate of Proposition~\ref{prop:A} has a minimum length. The stronger form in Lemma~\ref{lem:cost} is useful after the maximum is $o(k)$ in probability. We return to microscopic time $v$.

The first contact in Chapter~\ref{ch:compare} was a hypothetical violation of a barrier. The restart here is at the deterministic time $v_0=k/2$. At that time we know $P(v_0)/k$ tends to zero in probability, with no rate. For example, a height $\sqrt{k}$ would be consistent with this information. An excursion of duration $\sqrt{k}$ occupies only $1/\sqrt{k}$ units of $s$, below any fixed minimum length. We therefore need a bound whose error remains explicit on short excursions.

Take $x=0$, $c=3/4$ and $\theta=1/16$. Since the process is always nonnegative, on an event of probability tending to one, for all rows and columns and all intervals $J\subset[0,3k]$,
\[
 \Delta_J R_i+\Delta_J C_j
 \ge 2c|J|-2C-2\theta\Delta_J G.
\]
The purpose of retaining the last term is to eliminate it using the exact energy identity. Put
\[
 a=(1+2\theta)/2=9/16,\qquad
 W(v)=P(v)+a q(v).
\]
The letter $W$ now denotes a statistic of the reflected table.

\begin{lemma}\label{lem:slide}
There are constants $\kappa>0$ and $C_1<\infty$ such that with probability tending to one the following holds simultaneously for all $0\le u\le v\le3k$ and all cells positive on $(u,v)$:
\begin{align*}
 Y_{ij}(v)+a q(v)
 &\le Y_{ij}(u)+a q(u)\\
 &\quad-\kappa(v-u)+C_1\log k .
\end{align*}
\end{lemma}
\begin{proof}
The increment of the cell is at most
\[
 \Delta_J B_{ij}-2c|J|+2C+(1+2\theta)\Delta_J G
\]
by \eqref{eq:sk}. Adding $a\Delta_J q$ cancels the entire last term. The coefficient of $|J|$ becomes at most $-2c+1+2\theta=-3/8$. Use \eqref{eq:draw} with $b=1/8$ and $\sup |N|\le\log k$, the latter with probability tending to one. Absorb constant terms into $C_1\log k$ and take $\kappa=1/4$.
\end{proof}

The extra weight on $q$ is small but useful. It absorbs the time spent on windows discarded in the proof of the one-row estimate. This avoids any assumption of a deterministic upper bound on the total reflection in every short interval.

\section{Excursions beginning at zero}

The previous inequality only controls a positive excursion. A different cell may take over after hitting zero. At such a zero the energy term is a strict fraction of $W$, which permits a uniform estimate on the subsequent maximum.

\begin{lemma}\label{lem:restart}
On the event of Lemma~\ref{lem:slide}, for any $v_0\le v\le3k$,
\[
 W(v)\le
 \max\left\{W(v_0)-\kappa(v-v_0)+E,\,
 \frac{E}{1-\beta}\right\},
\]
where $E=C_1\log k$ and $\beta=a/(1+a)$.
\end{lemma}
\begin{proof}
Since $q\le P$, $a q\le\beta W$. Follow a maximizing cell at time $w$ backwards to its last zero since $v_0$, or to $v_0$ if it had no zero. The estimate gives
\begin{align*}
 W(w)\le E+\max\big\{&W(v_0)-\kappa(w-v_0),\\
 &\sup_{v_0\le u\le w}\{\beta W(u)-\kappa(w-u)\}\big\}.
\end{align*}
Fix the desired terminal time $v$ and put
\[
 L=\sup_{v_0\le w\le v}\{W(w)-\kappa(v-w)\}.
\]
Subtract $\kappa(v-w)$ before taking the supremum in the preceding inequality. Since
\[
 \beta W(u)-\kappa(v-u)\le\beta L,
\]
we find $L\le E+\max\{W(v_0)-\kappa(v-v_0),\beta L\}$. Solving this scalar inequality proves the claim because $W(v)\le L$.
\end{proof}

\fig{\begin{tikzpicture}[xscale=1.33,yscale=.76]
\draw[->](0,0)--(7,0) node[right]{$v-v_0$};
\draw[->](0,0)--(0,5.5);
\draw[sea,very thick](0,5)--(4,1)--(6.6,1);
\draw[rust,dashed](0,1)--(4,1);
\node[anchor=west] at (3.5,4.3){\small slope $-\kappa$};
\draw[->](3.5,4.1)--(2,3.05);
\node[above] at (5.2,1){\small $E/(1-\beta)$};
\end{tikzpicture}}{The bound in Lemma~\ref{lem:restart}. The return to zero of an individual coordinate costs at most a fraction $\beta$ of the current bound, plus the error.}

\section{Choice of the restart time}

\begin{proof}[Proof of Proposition~\ref{prop:small}]
Take $v_0=k/2$. By Proposition~\ref{prop:vanish} and $q\le P$,
\[
 W(v_0)\le (1+a)P(v_0)=\op(k).
\]
For fixed $\epsilon>0$, with probability tending to one this is at most $\kappa\epsilon k/2$. The decreasing term in Lemma~\ref{lem:restart} is then negative for all $v\ge v_0+\epsilon k$ for sufficiently large $k$. The second term bounds $P(v)$ by a fixed multiple of $\log k$ throughout the required interval.
\end{proof}

In particular the same maximum bound holds at the beginning and end of any subsequent smoothing interval contained in $[(1/2+\epsilon)k,2k]$. These are deterministic observation times. We do not condition the process on future success of an excursion estimate when applying its Markov property.

\chapter{Transportation through exponential variables}\label{ch:transport}
\section{Relative entropy off the affine hull}

We prove Proposition~\ref{prop:transport} in the ambient space $\R^{k\times k}$. The auxiliary product distribution need not satisfy the margin equations. The measures at the two ends of the comparison do satisfy them.

Write $m=k^2$, $r=m-d=2k-1$, and let $V_k$ be the $d$-dimensional volume of $k\B$. The affine hull is $\J+V$. Use orthonormal frames in $V$ and $V^\perp$ so that product volume in these coordinates is ambient volume. Let $\mathsf Q$ be the law of $m$ independent mean-one exponentials arranged in a square.

For Borel probabilities define
\[
 D(\nu\Vert\gamma)=\int f\log f\dd\gamma,\qquad
 f=\frac{\dd\nu}{\dd\gamma},
\]
when this derivative exists, with $0\log0=0$. A direct comparison to $\mathsf Q$ gives infinite relative entropy for a law on the polytope. The following volume estimate quantifies the cost of giving the law a small thickness in the $r$ missing directions.

\begin{lemma}\label{lem:vol}
The relative volume satisfies
\[
 \log V_k\ge m-\frac r2\log(2\pi e).
\]
\end{lemma}
\begin{proof}
Project a sample from $\mathsf Q$ orthogonally onto $V^\perp$. Its density $g$ with respect to relative Lebesgue measure there is the integral of the product density on the corresponding translate of $V$. The projected law has mean $\J$ and identity covariance on this subspace.

The density is log concave by marginalization. In this particular case one can see the assertion directly. On each slice the sum of all entries is fixed, so the exponential factor is constant. The volumes of the sections of the positive orthant are log concave on their support by inclusion of Minkowski combinations and Brunn--Minkowski. Multiplication by the exponential of a linear functional preserves this property.

The mean lies in the interior of the support because the original mean matrix has positive entries. The slice there has density factor $e^{-m}$ and volume $V_k$. Thus
\[
 \log V_k-m=\log g(\J)\ge\int g\log g
 \ge-\frac r2\log(2\pi e).
\]
The first inequality is Jensen's. The second is nonnegativity of entropy relative to the Gaussian with the same mean and covariance. The integrals are finite, for example by the exponential tail and the polynomial volume bound obtained from the total mass on a section.
\end{proof}

\section{Adding the missing directions}

Take a random table $Y$ with law $\nu$ as in Proposition~\ref{prop:transport}. Let $U_0$ be independent of $Y$ and uniform in the radius $1/k$ ball in $V^\perp$. Set
\[
 Z=Y+\J/k+U_0,\qquad \nu'=\cL(Z).
\]
The deterministic translation provides enough space for the ball even if a coordinate of $Y$ vanishes. Every entry of $Z$ belongs to $[0,L+2/k]$.

\fig{\begin{tikzpicture}[xscale=1,yscale=.93,>=stealth]
\draw[navy,->](0,0)--(8,0)node[right]{$V$};
\draw[navy,->](0,0)--(0,4)node[above]{$V^\perp$};
\draw[sea,very thick](1,.9)--(7,.9);
\fill[sea!12](1,2.1)rectangle(7,3.1);
\draw[sea,thick](1,2.1)rectangle(7,3.1);
\draw[navy,dashed](1,2.6)--(7,2.6);
\draw[rust,->,thick](2,.9)--(2,2.6);
\node[below] at (4,.9){\small original slice};
\node[above] at (4,3.1){\small translated slice with noise};
\draw[<->](7.35,2.1)--(7.35,3.1);
\node[right] at (7.35,2.6){$2/k$};
\end{tikzpicture}}{Orthogonal coordinates used for the entropy calculation. The vertical direction represents all $2k-1$ constraints. Thickness is exaggerated.}

Write $b_r$ for the volume of the radius $1/k$ ball in $\R^r$. The projection of $Z$ onto $V$ determines $Y$ by adding $\J$. The orthogonal component determines $U_0$. If $f$ is the density of $\nu$ relative to $\widehat\mu$, the ambient density of $Z$ on its support is $f(Y)/(V_k b_r)$. The expected sum of its coordinates is $m+k$. The product exponential density thus gives the exact identity
\[
 D(\nu'\Vert\mathsf Q)=D(\nu\Vert\widehat\mu)
 +m+k-\log V_k-\log b_r.
\]
The ball contains a cube of side $2/(k\sqrt r)$. Lemma~\ref{lem:vol} and $r=2k-1$ give
\begin{equation}\label{eq:thick}
 D(\nu'\Vert\mathsf Q)=O_C(k\log k).
\end{equation}
The estimate has the scale of the number of constraints times a logarithm, even though the probability density now lives in $k^2$ dimensions.

\section{A coordinate coupling}

\begin{lemma}
Let $\lambda$ be a probability law on the positive orthant in $\R^m$, absolutely continuous relative to a product probability $Q=\bigotimes_{i=1}^m Q_i$ with finite relative entropy. There is a coupling $(Z,W)$ of $\lambda,Q$ satisfying
\[
 \EE\#\{i:Z_i\ne W_i\}\le
 \sqrt{mD(\lambda\Vert Q)/2}.
\]
\end{lemma}

\begin{proof}
Reveal the coordinates in a fixed order. Given both histories up to step $i-1$, take a maximal coupling of the law of $Z_i$ conditional on its own history and the fixed law $Q_i$. One may sample their common part using the smaller density with respect to $Q_i$ and then, on the complementary event, sample the two disjoint residual laws. This prescription is measurable in the conditional densities. History values on null sets may be assigned the product transition.

At each step the second marginal is $Q_i$ independently of both histories. The first marginal has its prescribed conditional law. Hence this procedure gives the desired joint distribution. The mismatch probability at a step is the conditional total variation distance. By Pinsker's inequality it is at most the square root of half the conditional relative entropy. Taking expectations, summing and applying Cauchy--Schwarz gives the result by the chain rule for relative entropy.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:transport}]
Couple $\nu'$ to $\mathsf Q$ by the lemma, and denote the exponential sample by $W$. By \eqref{eq:thick} the expected number of mismatches is $O_C(k^{3/2}\sqrt{\log k})$. Clip $W$ at level $2L$ coordinatewise to obtain $W^b$. For large $k$, $Z$ is already below this level. Consequently
\begin{align*}
 \EE|Z-W^b|^2&\le4L^2\EE\#\{i:Z_i\ne W_i\},\\
 \EE|W^b-W|^2&=2m e^{-2L}.
\end{align*}
The last identity follows by integrating the exponential tail. Also $|Z-Y|\le1+1/k$. The triangle inequality in $L^2$ gives
\[
 W_2^2(\nu,\mathsf Q)=O_C(k^{3/2}\log^{9/2}k).
\]
A mismatch count alone cannot control a single exponential outlier. Clipping bounds the cost per mismatch and leaves a tail cost depending only on the exponential marginal.

Apply this argument separately to each measure in the proposition, then use the triangle inequality for the transportation distance. Both endpoints lie on the same convex polytope, so the final distance uses its intrinsic Euclidean metric.
\end{proof}

\chapter{Smoothing and the mixing threshold}\label{ch:finish}
\section{Heat flow from a singular law}

We spell out the analytic input with its normalization. On a closed bounded convex polytope with normalized relative volume $\pi$, write $S_t$ for the semigroup of the Neumann Laplacian. For $p>1$ and bounded nonnegative $f$ we use
\begin{equation}\label{eq:har}
 |S_tf(x)|^p\le S_t(f^p)(y)
 \exp\!\left(\frac{p|x-y|^2}{4(p-1)t}\right).
\end{equation}
This is the zero-curvature instance of Li's inequality \cite[Theorem 3.1]{li}. We give the details of the geometric hypotheses to cover corners as initial points.

The intrinsic metric is Euclidean since the body is convex. Relative volume has displacement-convex entropy by Euclidean displacement convexity: the straight-line transport interpolation of two laws supported on the body remains in the body. The constant normalization of volume adds a constant to the entropy. The Cheeger energy is half the usual integral of squared weak gradient. For the lower inequality restrict Lipschitz approximations to the interior and use weak lower semicontinuity. For the upper inequality approximate Sobolev functions by smooth restrictions, using extension from the Lipschitz domain and convolution. The boundary has zero relative volume. The energy is quadratic, giving the $\mathrm{RCD}(0,\infty)$ condition. The semigroup in \eqref{eq:har} is thus the weak Neumann heat flow already constructed. For continuous test functions the two continuous representatives agree everywhere by full support. At each fixed starting point and positive time these functions determine the transition law on the compact body. Thus the pointwise inequality also applies to bounded Borel functions of the reflected process, including starts at corners.

\begin{lemma}\label{lem:costent}
For any two initial laws on the polytope,
\[
 D(\nu S_t\Vert\gamma S_t)\le W_2^2(\nu,\gamma)/(4t).
\]
\end{lemma}
\begin{proof}
Apply \eqref{eq:har} to $f=e^{g/p}$ with bounded $g$. Taking logarithms and letting $p$ tend to infinity gives
\[
 S_tg(x)\le\log S_t e^g(y)+|x-y|^2/(4t).
\]
Integrate against any coupling of $\nu,\gamma$, use concavity of the logarithm, and minimize over the coupling. The supremum over $g$ in the variational formula for relative entropy gives the assertion.
\end{proof}

For comparison, the case $p=2$ of \eqref{eq:har}, integrated over $y$, bounds the $L^2(\pi)$ norm of the density from $x$ by $\exp(\mathrm{diam}(K)^2/(4t))$. Another time $u$ multiplies the centered norm by at most $\exp(-u/C_P)$. Choosing $t$ of order $\mathrm{diam}(K)\sqrt{C_P}$ and $u$ of the same order plus $O(C_P)$ yields the second bound of Chapter~4.

\section{Three further time intervals}

We now work on $k\B$. Fix $0<\epsilon<1/8$, put
\[
 t_0=(1/2+\epsilon)k,\qquad u=\epsilon k.
\]
Our goal is uniform convergence of the distance to zero at $t_0+3u$. The precise number of intervals only affects the choice of $\epsilon$.

It helps to read the estimates backwards. To use the spectral gap for time $u$, we will truncate a density at $e^h$ with $h\ll u/C_P$. To lose little mass we also need the entropy to be $o(h)$. The first entropy bound of order $k\log k$ cannot guarantee both requirements. Transport followed by a second application of heat flow leaves room for $h=k^{3/4}$.

\flathead{First interval.}
By Proposition~\ref{prop:small}, for a fixed $C$ sufficiently large, the event $P(t_0)\le C\log k$ has probability $1-o(1)$. Condition the law at $t_0$ on that event and call the resulting law $\sigma$. The operation changes the law in TV by $o(1)$ uniformly in the initial table. Use the independent coupling with $\widehat\mu$. Since $q\le P$ and $\EE_{\widehat\mu}q\le2$,
\[
 W_2^2(\sigma,\widehat\mu)
 \le 2k^2(C\log k+2).
\]
Set $\nu=\sigma\widehat P_u$. By Lemma~\ref{lem:costent} and stationarity,
\[
 D(\nu\Vert\widehat\mu)=O_\epsilon(k\log k).
\]

\flathead{Restriction after evolution.}
Let $E=\{y:\max y_{ij}\le\log^2 k\}$. Its probabilities under $\nu$ and $\widehat\mu$ both tend to one. For the former use Proposition~\ref{prop:small} at $t_0+u$ and the fact that the first conditioning discarded $o(1)$ mass. For the latter use Lemma~\ref{lem:tail}. Denote conditional laws by subscripts. The chain rule gives
\[
 \nu(E)D(\nu_E\Vert\widehat\mu_E)
 \le D(\nu\Vert\widehat\mu).
\]
Changing the reference back to $\widehat\mu$ adds $-\log\widehat\mu(E)$. The two laws $\nu_E,\widehat\mu_E$ thus meet the hypotheses of Proposition~\ref{prop:transport}.

\flathead{Second interval.}
Write $\lambda=\nu_E\widehat P_u$, $\gamma=\widehat\mu_E\widehat P_u$. By positivity and invariance, $\gamma\le\widehat\mu/\widehat\mu(E)$. Consequently
\begin{align*}
 D(\lambda\Vert\widehat\mu)
 &\le D(\lambda\Vert\gamma)-\log\widehat\mu(E)\\
 &\le W_2^2(\nu_E,\widehat\mu_E)/(4u)-\log\widehat\mu(E)\\
 &=O_\epsilon(k^{1/2}\log^{9/2} k).
\end{align*}
The metric comparison concerns two laws on the polytope. The auxiliary exponential product law has disappeared before application of the heat inequality.

\flathead{Third interval.}
Let $f$ be the density of $\lambda$ relative to $\widehat\mu$ and put $h=k^{3/4}$, $b=f\one_{\{f\le e^h\}}$. Since $z\log z\ge-1/e$, the removed mass satisfies
\[
 a=\int(f-b)\dd\widehat\mu
 \le \frac{D(\lambda\Vert\widehat\mu)+1/e}{h}=o(1).
\]
The removed portion and a stationary portion of the same mass differ by at most $a$ in TV after any further evolution. For the rest, $\int b^2\dd\widehat\mu\le e^h$. Centering the density, using reversibility and applying Lemma~\ref{lem:gap} gives
\[
 \|\lambda\widehat P_u-\widehat\mu\|_{\tv}
 \le a+\tfrac12\exp(h/2-u/C_P)=o(1).
\]
Indeed $C_P=O(\log k)$ in this dilation, so $u/C_P$ dominates $h$. The two restrictions each cost $o(1)$ in TV and these errors can only decrease under subsequent transitions. This proves the claimed uniform bound for the original process.

\section{The continuous main theorem}

\begin{proof}[Proof of Theorem~\ref{th:main} and Corollary~\ref{co:ratio}]
For any $c>1/2$ choose $\epsilon$ small enough that $1/2+4\epsilon<c$. The time just treated in the $Y$ clock corresponds to $(1/2+4\epsilon)/k$ for $X$. Contraction in TV gives the upper half of the theorem. Lemma~\ref{lem:early} gives the lower half for $I$, hence also for the worst case.

For a fixed threshold $\alpha$, the two distances at $(1/2-\delta)/k$ and $(1/2+\delta)/k$ are eventually strictly on opposite sides of $\alpha$ for every fixed $0<\delta<1/2$. This sandwiches both mixing times. Taking ratios of the resulting positive asymptotic equivalents gives the corollary.
\end{proof}

\section{A bound on the window}

We verify the regularity requirements for Salez's estimate \cite[Theorem 1]{salez}. This step is independent of the proof of the location. In this section the body is $\B$.

For each fixed $k$ and $t>0$, \eqref{eq:har} gives a bounded map $P_t:L^2(\mu)\to L^\infty(\mu)$, with point evaluations defined everywhere. Let $h_t(x,\cdot)$ be the density representing evaluation at $x$. For two starting points the same inequality gives
\[
 \int\left(\frac{\dd P_t(x,\cdot)}{\dd P_t(y,\cdot)}-1\right)^2
 \dd P_t(y,\cdot)\le e^{|x-y|^2/(2t)}-1
\]
by duality. Hence $P_t$ sends bounded functions to Lipschitz functions. By splitting time and using symmetry, the kernel
\[
 h_t(x,y)=\langle h_{t/2}(x,\cdot),h_{t/2}(y,\cdot)\rangle_\mu
\]
is bounded and Lipschitz in both variables. For instance, a split into quarters first gives uniformly bounded densities at time $t/2$ by Cauchy--Schwarz. Transition laws at any positive time are mutually equivalent by \eqref{eq:har} and equivalent to $\mu$ by invariance. The inner product is strictly positive. Compactness gives a positive lower bound.

For fixed $x$, $f=h_t(x,\cdot)$ belongs to the generator domain by the spectral theorem applied after a half step in time. If $\Phi$ is smooth near the range of $f$, testing the weak equation against $\Phi'(f)$ times a test function gives
\[
 \Delta\Phi(f)=\Phi'(f)\Delta f+\Phi''(f)|\nabla f|^2.
\]
The right side belongs to $L^2$ by the Lipschitz bound. This verifies the chain rule and domain conditions also for $\log f$, squares and products of the required functions. For $g=\log f$ and $s>0$, $P_sg$ is Lipschitz by synchronous contraction and belongs to the generator domain by spectral calculus. The same weak chain rule puts $(P_sg)^2$ in that domain. At $s=0$ the preceding argument applies directly. Thus the generator definition of the squared gradient is valid on both sides of the curvature inequality.

The gradient bound
\[
 |\nabla P_tg|^2\le P_t|\nabla g|^2
\]
holds for Lipschitz $g$ by synchronous reflection. Indeed the endpoint difference is bounded by the initial displacement, and the terminal point has a density, so that $g$ is differentiable there almost surely. Apply the upper differential bound along any sequence of displacements, use the Lipschitz constant for domination, and apply Jensen. This gives the curvature inequality required for the logarithm of the density.

\begin{proof}[Proof of Corollary~\ref{co:window}]
Salez's bound for a fixed start with mixing time $\tau$ is
\[
 \tau(a)-\tau(1-a)\le
 \frac{3C_P}{a^3}+3\sqrt{C_P\tau(1-a)/a^3}.
\]
The right side increases with $\tau(1-a)$, so the same estimate applies to the worst times by taking the supremum after moving $\tau(1-a)$ to the right. Insert $C_P=O(\log k/k^2)$ and Theorem~\ref{th:main}.
\end{proof}

In particular, the existence of a transition in a vanishing relative time interval also follows from the general criterion and the early lower bound alone. Determining the leading constant in the location required the upper comparison.

\flathead{A sharper window with a stronger spectral input.}
If one uses the dimension-free isotropic Poincar\'e bound of Bizeul, Klartag and Lehec \cite[Theorem 1.1 and (3)]{bkl}, the covariance calculation of Lemma~\ref{lem:gap} gives $C_P=O(k^{-2})$ on $\B$. The same window inequality then gives $O_a(k^{-3/2})$. The proof of the mixing location above uses only the logarithmic bound.

\chapter{Paths on the lattice of tables}\label{ch:paths}
\section{Fixing the dimension}

From now on $k$ is fixed and $n$ tends to infinity unless a second limit is specified. Constants in this and the next three chapters may depend on $k$. We identify a lattice point $z$ with the scaled integer matrix $a/n$ and write
\[
 S_n=\{a/n:a\in\XX_{k,n}\},\quad
 M_n=|S_n|,\quad
 \mu_n=M_n^{-1}\sum_{z\in S_n}\delta_z.
\]
We use $K_n$ both for the original kernel and for its transport by scaling. Graph distances $\rho_n$ always count unit moves, even on $S_n$.

\begin{lemma}\label{lem:lattice}
The point sets $S_n$ have covering radius $O(1/n)$ in $\B$. We have $M_n\asymp n^d$ and $\mu_n\Rightarrow\mu$.
\end{lemma}
\begin{proof}
For $i,j<k$ put $b_{ij}=(e_i-e_k)(e_j-e_k)^\top$. Their upper left blocks are the coordinate vectors, and the row and column conditions determine the rest. They are a basis of $V\cap\Z^{k\times k}$ over the integers. If $\Lambda$ denotes this lattice, then
\[
 S_n=(I+n^{-1}\Lambda)\cap\B.
\]
Use a half-open fundamental parallelepiped about each lattice point. Its scaled diameter is bounded by $C/n$, and its relative volume is $v_\Lambda/n^d$ for a constant $v_\Lambda>0$. The union of the cells centered at $S_n$ differs from the polytope only within $C/n$ of its boundary. The volume of this layer is $O(1/n)$ since there are finitely many facets and the body is bounded.

Thus $M_nv_\Lambda/n^d$ tends to $\vol(\B)>0$. Integrating a continuous function by the same cells and using uniform continuity proves weak convergence. One can first extend the function by nearest-point projection onto the convex body.

For the covering assertion move a given $x\in\B$ to $(1-\eta)x+\eta U$ with $\eta=2Ck/n$ for all sufficiently large $n$. Every entry is at least $2C/n$. Rounding to the center of a lattice cell changes each entry by at most $C/n$, giving a feasible table. The entire displacement is $O(1/n)$.
\end{proof}

\section{Circulations and legal moves}

For the following construction use unscaled integer matrices $a,b$. Direct one unit of flow from a row to a column for each unit of $a_{ij}-b_{ij}>0$ and in the reverse direction for each unit of deficit. All vertex imbalances vanish. Following directed edges until a vertex repeats yields a directed simple cycle. Removing one unit along it preserves balance. Iteration decomposes the difference into cycles with no cancellation.

Index one such cycle so that its decrements are $(i_j,l_j)$ and its increments are $(i_j,l_{j+1})$, indices read modulo $r$. Every required decrement is present when the cycle is executed. A cycle with $r$ rows can be implemented in $r-1$ rectangle steps. Swap columns $l_1,l_2$ in rows $i_1,i_2$, moving the first unit to $(i_1,l_2)$ and leaving a unit at $(i_2,l_1)$. Swap this latter unit with $(i_3,l_3)$ and continue. The last unit arrives at $(i_r,l_1)$.

\fig{\begin{tikzpicture}[scale=.88]
\foreach \x/\p/\q/\r in {0/0/1/2,4.4/1/0/2,8.8/1/2/0}{
\begin{scope}[xshift=\x cm]
\draw[navy!40,step=.85] (0,0)grid(2.55,2.55);
\foreach \i/\j in {2/\p,1/\q,0/\r}{\fill[sea] (.425+.85*\j,.425+.85*\i) circle(.18);}
\end{scope}}
\draw[->,rust,thick] (2.8,1.25)--(4.1,1.25);
\draw[->,rust,thick] (7.2,1.25)--(8.5,1.25);
\end{tikzpicture}}{Implementing a three-row cycle by two rectangles. Only the units involved in the cycle are shown. The unit in the first column is passed along successive rows.}

The endpoint after each completed cycle lies coordinatewise between $a$ and $b$. In particular we have proved connectivity. The length of the resulting path is at most $\|a-b\|_1/2$, where $\|\cdot\|_1$ is the sum of absolute entries. A single step has Frobenius length two. Consequently
\begin{equation}\label{eq:metric}
 \tfrac12|a-b|\le \rho_n(a,b)\le\tfrac k2|a-b|.
\end{equation}
For two permutation matrices with disjoint supports, their multiples by $n$ are separated by Frobenius distance $n\sqrt{2k}$. Conversely every pair of tables has entrywise $\ell^1$ distance at most $2kn$. The preceding path bound therefore gives
\[
 n\sqrt{2k}/2\le \operatorname{diam}(\XX_{k,n},\rho_n)\le kn.
\]

\section{Approximation of segments}

Group the signed cycle matrices occurring in the decomposition by type $g$, and write $b-a=\sum_g m_g g$. The number of possible types depends only on $k$. For $0\le\theta\le1$ set
\[
 z_\theta(a,b)=a+\sum_g\lfloor\theta m_g\rfloor g .
\]
No coordinate changes sign relative to the desired displacement. The rounded point is an integer table and
\[
 |z_\theta(a,b)-(1-\theta)a-\theta b|\le C_k .
\]
Here $C_k$ may be taken as the sum of the lengths of the possible cycle matrices. Choose a decomposition once for each ordered pair so the rounding rule is fixed.

The point of grouping the cycles is that the rounding error is governed by the number of types. If each unit of a long cycle decomposition were rounded separately the accumulated error could grow with the margins. We will use this single bound both for counting points near a corner and for controlling the number of paths that pass through a given edge.

\chapter{Volume and local energy}
\section{Cardinalities of balls}

Write $B(x,r)$ for a closed graph ball measured in unscaled units. In this chapter the center is an integer table. Put $V(x,r)=|B(x,r)|$.

\begin{lemma}\label{lem:balls}
Uniformly over $n,x$ and $r\ge1$,
\[
 V(x,r)\asymp \min(r,n)^d.
\]
In particular $V(x,2r)\le C V(x,r)$ for all positive radii.
\end{lemma}
\begin{proof}
The upper bound follows from \eqref{eq:metric} and lattice counting, together with $M_n=O(n^d)$. For the lower bound choose $\theta=\min(1,cr/n)$ with $c$ small and positive. For any table $y$,
\[
 |z_\theta(x,y)-x|\le C_k+\theta n\sqrt{2k}.
\]
Use \eqref{eq:metric} and choose $c$ so the second term contributes at most $r/2$ to the graph distance. For $r$ above a constant the entire image lies in the ball. If two points have the same image, their distance in the ambient metric is at most $2C_k/\theta$. Each image therefore has at most $C'\theta^{-d}$ preimages by lattice counting. The conclusion follows from Lemma~\ref{lem:lattice}. For bounded $r$ the center alone suffices. Balls of radius below one are singletons, so the doubling statement extends to all radii.
\end{proof}

\section{A path count with a common subdivision}

For a set of vertices $Q$ put $f_Q=|Q|^{-1}\sum_Q f$. Let
\[
 \E_Q(f)=\sum_{\{a,b\}\subset Q:\ a\sim b}(f(a)-f(b))^2
\]
count each nonloop edge once. We first allow a large fixed dilation of the ball in the energy.

\begin{lemma}\label{lem:largepi}
There is a fixed $A\ge2$ such that for $Q=B(x,r)$ and $r\ge1$,
\[
 \sum_{a\in Q}|f(a)-f_Q|^2
 \le Cr^2\E_{B(x,Ar)}(f).
\]
\end{lemma}
\begin{proof}
For every ordered pair $a,b\in Q$ take the same number $m=\lceil r\rceil$ of subdivisions. Join the points $z_{j/m}(a,b)$ successively by shortest paths. Consecutive points differ by at most $2C_k+4r/m$ in Frobenius norm. Equation \eqref{eq:metric} gives a constant bound on the length of each piece. Each point of piece $j$ is within a constant $W$ of
\[
 (1-j/m)a+(j/m)b,\qquad 0\le j<m .
\]
The full path has length $O(r)$ and lies within $B(x,Ar)$ for a fixed $A$.

Fix an edge and an index $j$. If $j/m\le1/2$, fix $b$ and vary $a$. Any two possible $a$ for which the piece uses the edge are within $4W$ of one another, because their coefficients are at least $1/2$. Hence there are at most a constant number of choices. If $j/m>1/2$, fix $a$ instead. Counting multiplicity within each bounded piece, the number of uses is at most $C|Q|$ at each index, or $Cr|Q|$ in all.

Now use the identity
\[
 \sum_Q|f-f_Q|^2=
 \frac1{2|Q|}\sum_{a,b\in Q}(f(a)-f(b))^2 .
\]
Cauchy--Schwarz along a path costs a factor of at most $Cr$. Interchanging the sums and applying the edge count gives the result.
\end{proof}

\fig{\begin{tikzpicture}[scale=.95]
\draw[sea!20,line width=22pt,line cap=round](.6,.5)--(9,2.8);
\draw[navy,dashed](.6,.5)--(9,2.8);
\draw[sea,very thick](.6,.5)--(2,.5)--(2,1.1)--(3.4,1.1)--(3.4,1.6)--(5,1.6)--(5,2.05)--(6.5,2.05)--(6.5,2.5)--(8,2.5)--(8,2.8)--(9,2.8);
\fill[rust](.6,.5)circle(.08)node[left]{$a$};
\fill[rust](9,2.8)circle(.08)node[right]{$b$};
\draw[<->,rust] (4.5,1.25)--(4.5,1.95);
\node[below] at (4.5,1.18){\small bounded error};
\end{tikzpicture}}{Schematic view of the rounded path. Fixing the subdivision index fixes the coefficient of each endpoint, even when the individual pieces have different lengths.}

\section{Reducing the dilation to two}

The preceding argument constructs paths near Euclidean segments. The factor $A$ records the cost of realizing those paths in graph distance. To localize the estimate we use small overlapping balls whose dilations stay in the desired region. The two tasks are to control fluctuation inside each ball and to compare the averages of neighboring balls. The latter comparison uses only paths in the graph of centers, whose size is bounded independently of the margin.

\begin{proposition}\label{prop:graphpi}
For all $Q=B(x,r)$,
\[
 \sum_Q|f-f_Q|^2\le Cr^2\E_{B(x,2r)}(f).
\]
\end{proposition}
\begin{proof}
Let $s=r/(4A)$. Suppose first $s\ge2$. Choose a maximal set of centers in $Q$ with mutual distances greater than $s$, including $x$. The radius $s$ balls cover $Q$ and the radius $s/2$ balls about the centers are disjoint. By Lemma~\ref{lem:balls} the number of centers is bounded and every covering ball has size comparable to $|Q|$.

Connect centers at distance at most $3s$. The resulting graph is connected. Indeed, follow a shortest path from a center to $x$ within $Q$ and replace each point by a covering center, keeping the endpoints. Consecutive centers are at distance at most $2s+1$. Between any two centers a simple path in the center graph has bounded length.

Two adjacent covering balls are contained in the radius $4s$ ball about one center. Its dilation by $A$ is contained in $B(x,2r)$. By Jensen's inequality relative to the average over the $4s$ ball and Lemma~\ref{lem:largepi}, the squared difference of the two covering averages is at most
\[
 Cr^2\,\E_{B(x,2r)}(f)/|Q|.
\]
Summing along the bounded paths gives the same comparison with the covering average at $x$. Use the latter as a common constant, sum the individual within-ball estimates, and use that $f_Q$ minimizes the squared error on $Q$.

If $1\le r<8A$ there are boundedly many vertices in $Q$, and paths through its center give the bound directly. If $r<1$ the variance vanishes.
\end{proof}

\chapter{Compactness of the lattice heat kernels}
\section{Applying graph regularity}

The directed transition probability on any present nonloop edge is
\[
 p=\frac1{4\binom{k}{2}^2}=\frac1{k^2(k-1)^2}.
\]
The vertex measure for the symmetric weights $K_n$ is counting measure, since the row sums are one. Every vertex has a loop of weight at least $1/2$. Thus the weighted and unweighted edge energies are comparable with constants depending on $k$. Lemma~\ref{lem:balls} and Proposition~\ref{prop:graphpi} verify volume doubling and the ball Poincar\'e inequality at all radii. They continue to hold when the radius exceeds the diameter.

Delmotte's graph in \cite[Section 1.1]{del} has infinitely many vertices. To obtain constants uniform over our finite graphs we first introduce an independent walk on the integers. The extra coordinate will disappear from both estimates below.

\begin{lemma}[Transfer from an infinite product]\label{lem:transfer}
For $m\ge1$ and $r=\rho_n(z,w)\le m$ there are positive constants independent of $n$ such that
\[
 \frac{c e^{-C r^2/m}}{V(z,\sqrt m)}
 \le K_n^m(z,w)\le
 \frac{C e^{-c r^2/m}}{V(z,\sqrt m)} .
\]
For $r>m$ the transition probability is zero. The discrete parabolic Harnack inequality of \cite[Section 1.3]{del} also holds on these finite graphs with constants uniform in $n$ for fixed cylinder proportions.
\end{lemma}

\begin{proof}
On $\Z$ let $L$ have steps $-1,0,1$ with probabilities $1/4,1/2,1/4$. Use the simultaneous transition kernel
\[
 \widetilde K((x,i),(y,j))=K_n(x,y)L(i,j)
\]
on $S_n\times\Z$. It has symmetric weights, vertex measure one, uniformly bounded degree and positive weights at least $p/4$, including loops. Every path projects to paths in the two factors. Conversely, pad the shorter of two shortest paths with holding steps and run both together. The product distance is therefore
\[
 \widetilde\rho((x,i),(y,j))=\max\{\rho_n(x,y),|i-j|\}.
\]
This gives a connected infinite graph. Every ball is a product $B\times J$ of balls of the same radius $R$, so doubling follows from doubling in the two factors.

For a function $f$ on the product let $b_j$ be its mean over $B$ at height $j$, and $\bar b$ the mean of these numbers over $J$. The variance decomposition is
\begin{align*}
 \sum_{B\times J}|f-\bar b|^2
 &=\sum_{j\in J}\sum_{x\in B}|f(x,j)-b_j|^2\\
 &\quad+|B|\sum_{j\in J}|b_j-\bar b|^2 .
\end{align*}
Apply Proposition~\ref{prop:graphpi} to the first term at each height. For $R\ge1$ the interval variance in the second term is bounded by
\[
 C R^2\sum_{j,j+1\in J}|b_{j+1}-b_j|^2 .
\]
Indeed, average the squared differences over all pairs, telescope along the interval and use Cauchy--Schwarz with path length at most $2R$. Each edge occurs for at most $|J|^2$ ordered pairs and $|J|\le 3R$. Jensen's inequality bounds each squared mean difference by the mean of the squared vertical differences. All horizontal and vertical edges used here are present in the doubled product ball. Their weights are bounded below by $p/4$. For $R<1$ the variance vanishes. This verifies the weighted Poincar\'e inequality with constants independent of $n$.

Apply \cite[Theorems 1.7, 3.8 and 3.10]{del} to this infinite graph. The Gaussian bounds from $(z,0)$ to $(w,j)$ in $m$ steps have denominator
\[
 V(z,\sqrt m)(2\lfloor\sqrt m\rfloor+1)
\]
and exponential factor $\exp(-c\max\{r,|j|\}^2/m)$ with constants appropriate to each bound. Summing the product probabilities over $j$ gives exactly $K_n^m(z,w)$. For the upper bound use $\max\{r,|j|\}^2\ge(r^2+j^2)/2$ and sum the Gaussian in $j$, at cost $O(\sqrt m)$. For the lower bound keep only $|j|\le\lfloor\sqrt m\rfloor$. These endpoints are reachable since $r\le m$. The squared distance is at most $r^2+m$ and the number of retained terms cancels the interval factor in the denominator.

Finally, extend any local nonnegative solution of the discrete heat equation constantly in height, including the extra spatial layer needed for one step. Because $L$ has row sums one, this is a solution for $\widetilde K$. Apply the product Harnack inequality and compare points of height zero. The distances and the time separation condition at these points are exactly those in the finite graph.
\end{proof}

\section{Bounds at positive scaled times}

Define the density relative to $\mu_n$ by
\[
 H_m(z,w)=M_n K_n^m(z,w).
\]
For fixed $0<a<b$, when $an^2\le m\le bn^2$, the graph diameter is eventually smaller than $m$ and the balls at scale $\sqrt m$ contain a positive fraction of the vertices. Hence
\begin{equation}\label{eq:twoside}
 0<c_{a,b}\le H_m(z,w)\le C_{a,b}
\end{equation}
for all states and sufficiently large $n$.

\section{A bound at small times}

The upper estimate also yields a tail bound independent of the starting point. Partition the state space into shells of thickness $\sqrt m$ around $z$. On shell $j$ the exponential is at most $e^{-c j^2}$ and the volume ratio is bounded by $C(j+2)^d$. Consequently
\begin{equation}\label{eq:tailwalk}
 K_n^m(z,\{\rho_n(z,\cdot)>R\sqrt m\})
 \le C\sum_{j\ge\lfloor R\rfloor}(j+2)^d e^{-cj^2}.
\end{equation}
This works for $m=1$ as well as for $m$ of diffusive order. For small $m$ some shells beyond the maximal reachable distance are empty.

\section{Time regularity}

Since $K_n$ is half-lazy and symmetric, its spectrum lies in $[0,1]$. For $l=\lfloor m/3\rfloor$, write the one-step difference as the kernel of
\[
 K_n^l\, K_n^{m-2l}(K_n-I)\, K_n^l .
\]
In $L^2(\mu_n)$ the evaluation vector after $l$ steps has squared norm $H_{2l}(z,z)$. Cauchy--Schwarz and the spectral theorem give
\begin{align*}
 |H_{m+1}(z,w)-H_m(z,w)|
 &\le\sqrt{H_{2l}(z,z)H_{2l}(w,w)}\\
 &\quad{}\times\max_{0\le q\le1}q^{m-2l}(1-q).
\end{align*}
The scalar maximum is at most $1/(m-2l+1)$. On each compact interval of positive scaled times, \eqref{eq:twoside} yields $O_{a,b}(n^{-2})$ for this difference. Summing controls increments of the time argument with at most one additional step from the floor function.

\section{Spatial regularity}

Fix the other kernel variable $w$. Write $u(j,z)=H_j(z,w)$, a discrete heat solution. Consider a cylinder with terminal time $m$, spatial radius $R$ and time depth $R^2$. Work first with large integer $R$ and an initial cylinder whose times lie in a compact positive scaled interval.

Write $q=\lfloor R/2\rfloor$. Apply Lemma~\ref{lem:transfer} to the two differences between $u$ and its extrema on the large cylinder, taking both differences nonnegative. A positive constant may first be added and then sent to zero. The smaller cylinder starts at $m-q^2$ and has radius $q$. Since $q+1\le R$, the extra spatial layer lies inside the large cylinder.

Use the proportions $(1/2,1/4,1/2,3/4,1)$ in the discrete convention of \cite[pp.~188--189]{del}. The spatial comparison ball has radius $q/2$. The early and late bands consist of integer times in the closed intervals
\[
 [m-3q^2/4,m-q^2/2],\qquad [m-q^2/4,m].
\]
For $q\ge4$ the time separation is at least $q^2/4\ge q$, sufficient for any two comparison points. At a point of the early band one of the two differences is at least half the large oscillation. Harnack bounds that difference below throughout the late band by the large oscillation divided by $2C_H$. This band includes the full terminal cylinder of radius $\lfloor R/8\rfloor$. Its oscillation thus contracts by a factor at most $1-1/(2C_H)$.

\fig{\begin{tikzpicture}[xscale=.95,yscale=.8]
\draw[navy](0,0)rectangle(9,4);
\draw[navy,dashed](6,1)rectangle(9,3);
\fill[sea!22](6.75,1.5)rectangle(7.5,2.5);
\fill[rust!20](8.25,1.5)rectangle(9,2.5);
\draw[navy,->](0,-.35)--(9.5,-.35)node[right]{$j$};
\node[below] at (8.9,-.35){$m$};
\node[sea] at (6.9,3.48){\small early};
\node[rust] at (8.6,3.48){\small late};
\end{tikzpicture}}{Nested cylinders for oscillation decay, drawn schematically. The vertical coordinate represents distance from a fixed spatial center.}

Iterate from radius comparable to $n$, small enough that the initial time is still at least $an^2/2$, down to a radius comparable to $1+\rho_n(z,z')$. For distances already larger than the initial radius use the uniform bound. This gives some $\beta>0$ with
\[
 |H_m(z,w)-H_m(z',w)|
 \le C_{a,b}\left(\frac{1+\rho_n(z,z')}{n}\right)^\beta .
\]
Reversibility gives the same estimate in the other variable.

\section{Passage to a continuous kernel}

By \eqref{eq:metric}, the spatial modulus just proved tends to zero when the distance between scaled points tends to zero and $n$ grows. Choose approximating lattice points for a countable dense subset of $\B$ and first extract limits at those points and rational times. The time and space bounds extend the limit to a continuous function and give uniform convergence on lattice points in each compact interval of positive times by a finite net.

Thus from any sequence one can extract a subsequence and a kernel $h(t,z,w)$ satisfying
\[
 \sup_{\substack{a\le t\le b\\z,w\in S_n}}
 |H_{\lfloor n^2t\rfloor}(z,w)-h(t,z,w)|\to0 .
\]
The same subsequence works on all such intervals by diagonalization. Symmetry, total mass and the semigroup law pass to the limit by weak convergence of $\mu_n$ and the one-step bound. Identification of this kernel requires a boundary argument.

\chapter{Identifying the boundary condition}
\section{The discrete energy}

Let $\mathcal R$ consist of the $\binom{k}{2}^2$ rectangles
\[
 g=(e_i-e_j)(e_l-e_m)^\top,\qquad i<j,\quad l<m .
\]
There is one orientation per rectangle. For a function on $S_n$ define
\[
 D_g^n f(z)=
 \begin{cases}
 n(f(z+g/n)-f(z))&z+g/n\in S_n,\\
 0&\text{otherwise}.
 \end{cases}
\]
Only in this discrete difference do we set the derivative to zero on a missing edge. The limiting test functions will be unrestricted on the boundary.

\begin{lemma}\label{lem:energy}
For functions $f,h$ on $S_n$,
\[
 n^2\langle f,(I-K_n)h\rangle_{\mu_n}
 =p\sum_{g\in\mathcal R}\langle D_g^n f,D_g^n h\rangle_{\mu_n}.
\]
In the tangent space,
\[
 p\sum_{g\in\mathcal R}g\otimes g=d^{-1}I_V .
\]
\end{lemma}
\begin{proof}
Symmetry writes the left side as half the sum over directed edges of the products of increments times the scaled conductance. The two orientations give identical contributions, leaving the factor $p$. The matrix of the quadratic form $\sum_{i<j}(w_i-w_j)^2$ is $kI-\J$. Its tensor product with itself is $k^2\Pi$ in matrix coordinates. Multiplication by $p=1/(k^2(k-1)^2)$ proves the second identity.
\end{proof}

For smooth $f$ restricted to the grid, the energy is bounded by a constant depending on $k$ and the gradient bound. A separate consistency check in the relative interior gives
\[
 n^2(K_n-I)f\longrightarrow d^{-1}\Delta f.
\]
At a face a first-order term can remain because of rejected steps. We identify the operator at the boundary through the symmetric form.

\section{Weak derivatives of evolving data}

Choose $f$ smooth on a neighborhood in the affine hull and set
\[
 u_n(t,z)=K_n^{\lfloor n^2t\rfloor}f(z).
\]
On a kernel subsequence as in Chapter~22 the limit at positive times is
\[
 u(t,z)=\int_{\B} h(t,z,w)f(w)\dd\mu(w).
\]
Convergence is uniform over $S_n$ on compact positive time intervals. This follows from uniform kernel convergence and weak convergence of the measures, using a finite net of the continuous functions of $w$ parametrized by $t,z$.

The discrete energies of $u_n(t)$ are bounded uniformly in $n,t$ by the initial energies, by the spectral theorem. Fix $T>0$. For each $g$ the measures
\[
 D_g^n u_n(t,z)\dd\mu_n(z)\dd t
\]
have bounded total variation on $[0,T]\times\B$. After further extraction they converge weakly to signed measures. Against a continuous function $\psi$ the absolute value of each limit functional is bounded by
\[
 C\left(\int_0^T\int_{\B} |\psi|^2\dd\mu\dd t\right)^{1/2}.
\]
This follows from Cauchy--Schwarz and weak convergence of the product measures. The limit is therefore represented by an $L^2$ density.

For a smooth test compactly supported in the relative interior and away from the time endpoints, shifting by $g/n$ in the lattice sum gives
\[
 \int D_g^nu_n\,\psi\dd\mu_n
 =-\int u_n\, n(\psi(z)-\psi(z-g/n))\dd\mu_n
\]
for large $n$. There is no boundary term on this support. The right side, integrated in time, identifies the limit density as $\partial_g u$. Relative boundary has zero volume, and $\mathcal R$ spans $V$, so $u\in L^2([0,T],H^1(\B))$.

\section{Testing up to the faces}

Take a smooth time-dependent test function $\phi$ on the closed body with $\phi(T)=0$. In the energy pairing one may replace $D_g^n\phi$ by $\partial_g\phi$ with error tending to zero. On a valid edge the difference is $O(1/n)$, uniformly. On an invalid edge $D_g^nu_n$ is zero. This argument uses only bounded energy and never assumes that the energy of $u_n$ in a thin layer is negligible.

The two uses of test functions have different purposes. Interior tests identify the density of the limiting differences. The $L^2$ bound rules out a separate part of that limit supported on a face. We can therefore pair the differences with a smooth gradient all the way to the boundary. If we also required the heat equation tests to vanish there, we would lose the information that determines the flux.

To make the time scaling explicit put $\delta=n^{-2}$, $u_j=K_n^j f$, $\phi_j=\phi(j\delta,\cdot)$. The exact one-step relation is
\[
 \langle u_{j+1}-u_j,\phi_j\rangle_{\mu_n}
 =-\delta p\sum_g\langle D_g^n u_j,D_g^n\phi_j\rangle_{\mu_n}.
\]
Summing for $j=0,\ldots,m-1$ gives on the left
\begin{align*}
 \langle u_m,\phi_{m-1}\rangle_{\mu_n}
 &-\langle f,\phi_0\rangle_{\mu_n}\\
 &-\sum_{j=1}^{m-1}\langle u_j,\phi_j-\phi_{j-1}\rangle_{\mu_n}.
\end{align*}
Choose $m=\lfloor T/\delta\rfloor$. The terminal term tends to zero. Uniform boundedness of $u_n$ controls the time integral near zero, and the energy bound controls the gradient pairing on the same interval. Smoothness of $\phi$ permits shifting its time argument by one mesh step. Passing to the limit using Lemma~\ref{lem:energy} gives
\begin{equation}\label{eq:weak}
 \begin{split}
 -\int_0^T\langle u,\partial_t\phi\rangle_\mu\dd t
 &+\frac1d\int_0^T\langle\nabla u,\nabla\phi\rangle_\mu\dd t\\
 &=\langle f,\phi(0)\rangle_\mu .
 \end{split}
\end{equation}
This is the weak Neumann equation. In particular there is no extra surface measure carrying a holding time in the limit.

\section{Uniqueness of the kernel}

For the difference $w$ of two solutions of \eqref{eq:weak}, use the test $\phi(t)=\int_t^T w(s)\dd s$. To justify it, approximate $w$ in $L^2([0,T],H^1)$ by smooth functions, then take their integrals from $t$ to $T$. Smooth spatial approximation holds by extension and convolution, or by contraction towards the barycenter before convolution. Both the test gradients and the time derivatives converge in the needed spaces. The result is
\[
 \int_0^T\|w(t)\|_2^2\dd t+
 \frac1{2d}\left\|\int_0^T\nabla w(t)\dd t\right\|_2^2=0 .
\]
The semigroup $P_{t/d}$ of Chapter~\ref{ch:brown} solves the equation. Thus $u(t,z)=P_{t/d}f(z)$ almost everywhere and then everywhere at positive times by continuity and full support. Smooth functions are uniformly dense in continuous functions on $\B$, so the kernel is uniquely determined. Every extracted subsequence has this same limit. In terms of the continuous density $h_s(z,w)$ of Chapter~\ref{ch:finish}, we have proved
\[
 \sup_{a\le t\le b,\ z,w\in S_n}
 |H_{\lfloor n^2t\rfloor}(z,w)-h_{t/d}(z,w)|\to0
\]
for all $0<a<b<\infty$. This holds for rows starting on any face, including a prescribed permutation vertex.

\chapter{Profiles, thresholds and examples}\label{ch:profile}
\section{All starting points and all times}

At a lattice point $z$ the stationary distance is
\[
 D_n(nz,m)=\frac12\int_{S_n}|H_m(z,w)-1|\dd\mu_n(w).
\]
For $m=\lfloor n^2t\rfloor$, the result of the preceding chapter shows convergence to $F_k(z,t/d)$ uniformly on compact positive time intervals. To replace the lattice integral by a volume integral, take a finite uniform net in the compact family
\[
 \{w\mapsto |h_{t/d}(z,w)-1|:z\in\B,\ a\le t\le b\}.
\]
On each member of the finite net weak convergence suffices.

\flathead{Small times.}
Let $\eta>0$. A Frobenius ball of radius $\eta$ in scaled coordinates has $\mu_n$-mass at most $C(\eta+1/n)^d$ by lattice counting. Its complement has graph distance greater than $n\eta/2$ from the center since the original step length is two. For $1\le m\le n^2t$ the upper bound in \eqref{eq:tailwalk} applies with $R=\eta/(2\sqrt t)$. For $m=0$ the probability outside the ball is zero.

Choose $\eta$ small and then $t$ small. Testing the ball shows that all the discrete distances on this initial time interval are arbitrarily close to one for large $n$. The continuous distances obey the same conclusion by convergence at each fixed positive time, the density of lattice points and continuity in the starting point. At time zero the discrete distance is $1-1/M_n$.

\flathead{Large times.}
Fix $s>0$. The positive minimum of $h_s$ on the compact product provides $0<c_s<1$ such that $P_s(z,\cdot)\ge c_s\mu$ for every $z$. Subtract this common mass and normalize to obtain
\[
 F_k(z,t+s)\le(1-c_s) F_k(z,t).
\]
Iteration gives uniform convergence to zero. Choose a fixed large time at which the limiting distances are small and apply the compact-interval result there. Monotonicity bounds all later discrete distances. The first assertion of Theorem~\ref{th:profile} follows.

\section{Crossing a fixed threshold}

Strict decrease for a specified start requires ruling out exact stationarity at a finite time. If $F_k(z,t)=0$ at positive time, continuity in $w$ gives $h_t(z,w)=1$ everywhere. In particular
\[
 0=h_t(z,z)-1=\int_{\B} (h_{t/2}(z,w)-1)^2\dd\mu(w).
\]
Thus the same row is stationary at half the time. Iteration contradicts the estimate near zero. The contraction just proved now implies strict decrease, for every row and for the supremum. This also explains why an average over starting states would be inadequate for the vertex conclusion.

\begin{proof}[Completion of Theorem~\ref{th:profile}]
For fixed $\alpha$ the equation $F_k(z,s)=\alpha$ has exactly one solution $\tau_k(z,\alpha)$. These solutions lie in a common compact subinterval of $(0,\infty)$ and are continuous in $z$, by subsequence compactness and uniqueness.

Set $b(z)=d\tau_k(z,\alpha)$. For $0<\eta<\min b$ the functions $F_k(z,(b(z)-\eta)/d)-\alpha$ and $\alpha-F_k(z,(b(z)+\eta)/d)$ have positive minima. The uniform convergence of profiles brackets every discrete crossing between the two corresponding rounded times, up to one step. Letting $\eta$ go to zero proves the second assertion.
\end{proof}

\section{Order of limits}

\begin{proof}[Proof of Theorem~\ref{th:discrete}]
Taking the maximum on the dense grids and evaluating at the particular grid point $I$ gives
\[
 \lim_{n\to\infty}T_{k,n}^\sigma(\alpha)/n^2
 =d\tau_k^\sigma(\alpha),\qquad \sigma\in\{I,*\}.
\]
The passage to a maximum uses continuity of the threshold function. Dividing by $k$ gives $(d/k^2)k\tau_k^\sigma(\alpha)$ on the right. Since $d/k^2\to1$, Theorem~\ref{th:main} applies.

At $\lfloor ckn^2\rfloor$ steps the corresponding heat time is $ck/d$. Multiplying by $k$ gives $ck^2/d\to c$. For $c\ne1/2$ we can bracket this last number between two fixed points on the same side of $1/2$. The profile conclusion follows by monotonicity.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:obstruction}]
Use $n=k$. For an unscaled table $a$ put $W=k^2-\tr a$ and let $S$ be the number of positive cells. Every positive off-diagonal entry contributes at least one to $W$, so $S\le k+W$.

A signed rectangle is specified by the unordered pair of cells to be decreased, in distinct rows and columns. For a legal proposal these cells are positive. The sum over legal proposals of the number of decremented diagonal entries is at most $kS$ by counting the chosen diagonal cell first. Write $D=k^2(k-1)^2$. Each proposal has probability $1/D$, and increases to the trace only help the upper bound. Hence
\[
 \EE[W_{j+1}-W_j\mid a_j]\le k(k+W_j)/D .
\]
Since $W_0=0$, iteration gives $\EE(k+W_j)\le k e^{kj/D}$. At the time in the proposition this is $k^{2-\delta+o(1)}=o(k^2)$. With probability tending to one, the trace exceeds $k^2/2$. At stationarity its expectation is $k$, so the probability of the same event is at most $2/k$. This proves the asserted separation and divergence.
\end{proof}

\section{The segment revisited}

\begin{proof}[Proof of Proposition~\ref{prop:segment}]
The derivative of $x(u)$ has length two. In arclength the Neumann eigenfunctions are the constant and the functions $\sqrt2\cos(j\pi u)$ for $j\ge1$ with respect to normalized volume. The eigenvalues of the negative generator are $j^2\pi^2/4$. The expansion gives the stated density.

To see endpoint maximality, let $g_t$ be the heat kernel from zero on the circle of circumference two for generator $\partial_u^2/4$, relative to uniform probability. Its Fourier expansion has constant term one and cosine coefficients $2e^{-j^2\pi^2t/4}$. The interval kernel from $u$, as a function of $w$, is
\[
 \tfrac12\{g_t(w-u)+g_t(w+u)\}.
\]
This is even and periodic, so its TV distance to the constant density can be computed on the full circle. Convexity and translation invariance bound it by the distance of $g_t$ from one. At $u=0$ the two terms coincide and equality holds. Symmetry gives the other endpoint.

For the finite path, use the vectors
\[
 f_j(l)=\cos\big(j\pi(l+1/2)/(n+1)\big),
 \quad 0\le l\le n .
\]
At an interior site the averaging weights $1/4,1/2,1/4$ yield the multiplier $(1+\cos(j\pi/(n+1)))/2$. The same calculation holds at either endpoint by extending the vector to the adjacent ghost site with the endpoint value. The multipliers are distinct for $j=0,\ldots,n$ and give the full spectrum.
\end{proof}

For instance the inverse gap at $k=2$ is $\csc^2(\pi/(2(n+1)))$. Its ratio to $n^2$ tends to $4/\pi^2$, the reciprocal of the first nonzero Neumann eigenvalue on the induced segment. This check uses the exact holding weights at both endpoints.

\backmatter
\renewcommand{\bibname}{References}
\begingroup\small\linespread{1.0}\selectfont

\endgroup

\end{document}